\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from Energy Conservation and Physical Replacement},pdfsubject={Energy tests, independent recovery and complex quantum instruments},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\fg}{\mathfrak g}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\PU}{\mathrm{PU}}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\tr}{\operatorname{tr}}

\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from\\[.15em] Energy Conservation and Physical Replacement}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}
\begin{abstract}
What does a conserved energy tell us about the information left
in a particle after a collision? Its energy distribution can stay fixed
while an input difference disappears from its marginal and survives
in correlations. We give two results for a continuous interaction reversible
on an isolated pair of identical finite-dimensional systems with
irreducible, setting-dependent marginal velocities. First, distinct
sums of boundary energies, two moment tests and a calibrated physical
exchange force each sharp setting to return uncorrelated. We derive
the complex density-matrix state space. Continuity with one spectator
fixes the dimension of the pair. Either a spanning preparation family
or a separating readout family then gives compatible quantum composition
and exact implementation of every finite instrument on the types generated
by the elementary system. Second, for an independent return apparatus
with no access to the old record, the quadratic energy expenditure
bounds the second derivative of the log determinant of a table
of product probabilities.
With calibrated probe states and a gap, the marginal velocities give a positive
threshold for the quadratic cost of any noncomplex wire.
A cost below the threshold selects the complex field. We exhibit saturation of the
threshold for the calibrated signal energy in every real matrix
order and show why a fourth-order deficit still allows cumulative
loss under repetition.
\end{abstract}

\section{What can energy measurements certify?}

Imagine sending a signal through a sequence of particles, each
prepared in a known state. The interaction is reversible on each pair.
After every collision the old particle is put away. Does repeating
the experiment erase a difference between two initial signals? Testing
the spent particles one by one need not settle the question. A record
can reside entirely in correlations.

We study two ways to address this problem. In the first experiment
one can exchange a used device with a fresh copy while recording
which route was taken. The record has a second calibration on pairs
of identical inputs. This converts a statement about the energy
distribution of one outgoing particle into an identity for the full
joint state. It matters that the exchange transports correlations.
In the second experiment the used device is inaccessible. A new
apparatus tries to restore the signal. We ask how much energy the
rest of the laboratory must deliver in the process.

The statistic connecting the experiments is the log determinant
$\ell(t)$ of a table of product probabilities relative to its value
before the interaction. The sign of its second derivative is a
geometric question. Even when the full motion is reversible, the
independent input space and the kernel of product readout need not
be orthogonal in an invariant metric. We prove the sign and bound
the magnitude by losses on the two individual ports. This comparison
makes an energy test on one retained system informative about the
geometry of a pair.

\paragraph{Related work.}
Repeated interactions can thermalize a signal \cite{scarani,ziman}.
Barnum, M\"uller and Ududec \cite[Definition~30 and Theorem~31]{energy}
use energy observability together with single-system postulates to
select complex quantum state spaces. Giannelli and Chiribella
\cite[parts (c)--(e)]{collision} derive an observable--generator
duality and a quantum reconstruction from a universal collision
model stationary on every identical pair, with additional structural
axioms. Here a single contact is tested in two roles. Its boundary
energies are calibrated observables. We assume neither a map assigning
an observable to every generator nor stationarity on all identical
inputs. In fact the two energy measurements can have different bases.

The controlled exchange is familiar from state comparison
\cite{ekert}. Our calibration concerns both the conditional routes
and the state of their record. The distinction matters in theories
with pure marginals and nonproduct extensions \cite{simplicial}.
For the return problem, access to information from the environment
can help \cite{gw}. We restrict recovery to the retained system
and new equipment, as in the quantum channel quasi-inversion problem
\cite{inverse}. We bound the mean net energy delivered to the signal.
The energy initially required in a battery to implement a target
gate \cite{renner} is a different resource.

Volume change is used to study quantum dynamical maps \cite{volume},
and ratios of probability determinants can cancel fixed preparation
and measurement factors \cite{ratio}. We keep the product table
even when additional joint coordinates are present, as in real or
latent quantum models \cite{hardy,latent}. Other reconstructions use
local equivalence and purification \cite{nak,ordinary}, homogeneity
and pure transitivity \cite{buw}, or reversible orbit conditions
\cite{orbit}. De la Torre et al.\ \cite{localstructure} study
continuous reversible interactions for locally quantum bits. Here
the wire geometry is unknown and we require no initial assumption
of local tomography or pure-state transitivity.

\paragraph{Scope of the contribution.}
The local cone reduction, the zero-curvature field criterion and
the two rank-one probe constructions are shared with
\cite{curvature}. The final control argument and the example of a
generating interaction also appear in \cite{curvature,contact}.
We include the arguments needed here. Our questions are how a
calibrated exchange forces complete return and how the two
marginal losses constrain the product determinant. The latter
comparison gives a quantitative energy test. For the pair dimension
we give a direct proof using the exchange calibration and invertible
extensions of selected rotations.

\paragraph{Guide to the results.}
The two experiments and the main statements are in
Section~\ref{sec:tests}. The local geometry and the comparison of
losses occupy Sections~\ref{sec:localgeometry} and~\ref{sec:loss}.
Section~\ref{sec:account} proves the energy bound. Sections~\ref{sec:replace}
through~\ref{sec:actual} prove the replacement theorem, including
the passage from the pair to arbitrary systems. Section~\ref{sec:limits}
gives obstructions and tests the constants on explicit models.

\section{Boundary experiments and main results}\label{sec:tests}
\subsection{Systems, contacts and observed probabilities}

We work in a finite-dimensional causal operational theory
\cite[Appendix~A]{nak}. A type $X$ has a closed, pointed, generating
cone $C_X\subset V_X$, a unique deterministic effect $u_X$ and a
compact spanning base $\Omega_X=\{x\in C_X:u_Xx=1\}$. Every point of
this base is preparable, also for composites. Its extreme points are
called pure. Each branch of a finite instrument acts by a positive
linear map, with the output mass giving the branch probability. The
sum over outcomes is a channel. Effects have trivial output. Physical
effects separate states, span the dual, and can be grouped with their
complements into binary tests.

We allow discards, trivial systems, finite classical randomization,
coarse-graining, control on earlier outcomes and finite sequential
and parallel composition. Parallel composition is bilinear on events,
respects interchange and factors probabilities on independent
experiments, with $u_{XY}=u_X\otimes u_Y$. Permutations and regroupings
are natural reversible identifications. Equality of operations means
equality in every experiment, including with arbitrary untouched
references. An \emph{actual} instrument has a finite implementation
of all branches together at their prescribed probabilities. We
use instruments with fixed input and output types. In matrix
coordinates a quantum instrument is a finite family of completely
positive maps with trace-preserving sum. We impose no closure
assumption on the physically available operations. Before local
tomography is established, equality of actions on an isolated type
can be weaker than equality of operations.

Fix a nontrivial system $A$ called a wire and write
\[
 V=V_A,\qquad n=\dim V,\qquad u=u_A,\qquad W=\ker u,\qquad
 V_m=V_{A^m},\qquad \omega=\text{centroid of }\Omega_A .
\]
The centroid in affine volume is interior and fixed by every base
automorphism. Independent preparation and product readout give
\[
 V\otimes_{\R}V\xrightarrow{\ i\ }V_2
                  \xrightarrow{\ \pi\ } V\otimes_{\R}V,\qquad \pi i=I .
\]
To check linearity on isolated vectors, fix one input of a joint
test. This induces an effect on the other wire and respects all
linear relations among preparations. Joint effects separate states.
Dually, a local outcome on either side of a joint state leaves a
substate on the other side, so linear relations among outcome rows
are respected. The two maps are therefore well defined, and
factorization gives the displayed identity. Write $P=\im i$ and
$K=\ker\pi$. For the product span and the invisible subspace see also
\cite[Definition~5]{hidden}. Local tomography means that product effects separate
states for every pair of types. The first question for a pair of wires is whether $K=0$.

\paragraph{Isolated contact assumptions.}
For each real $t\ge0$ an actual channel $T_t$ is available on
an ordered pair. On that
pair it forms a continuous semigroup from the identity and maps
$\Omega_{AA}$ onto itself. Write $T_t=\exp(tL)$ there. The inverse
need not be an available instruction. Define
\begin{align*}
 R(t)&=\pi T_t i,\qquad A_0=\pi Li,\qquad F=\pi L^2i,\\
 D_y x&=(\id\otimes u)A_0(x\otimes y),\qquad
 E_x y=(u\otimes\id)A_0(x\otimes y).
\end{align*}
On differences, we test the following two conditions. The
slopes $D_y,E_x$ for all normalized settings act jointly
irreducibly over $\R$ on $W$, meaning there is no common nonzero
proper invariant real subspace. At least one restriction varies
with the setting. We call these, together with the isolated semigroup
conditions, the \emph{isolated assumptions}. We use no continuity
of extensions until it is specified.

Choose bases of normalized inputs and of physical outcome rows on
each wire. Form the square table $C(t)$ using their products on
input and output. On an interval about zero where the table is nonsingular
the basis changes cancel in the ratio
\begin{equation}\label{eq:det}
 \ell(t)=\log\left|\frac{\det C(t)}{\det C(0)}\right|
       =\log|\det R(t)|,\qquad
 \ell''(0)=\Tr(F-A_0^2).
\end{equation}
The last equality follows by expansion about the identity.
All measured derivatives are right derivatives. We use $\Tr$ for
matrix or linear operator trace, as indicated by its argument.
Compressing the pair evolution need not preserve the semigroup law.

\subsection{Sharp energies and a physical replacement}\label{sec:grid}

\paragraph{Boundary energies.}
Take two finite measurements $(f_i)$ and $(g_j)$ on $A$, one for
each role. Each outcome has a unique state giving it with certainty,
denoted by $a_i,b_j$ respectively. They are pure, since the certain
face is a singleton. There are strictly positive probability weights
with $\sum_i\alpha_i a_i=\sum_j\gamma_j b_j=\omega$. Assign values
$\varepsilon_i,\varphi_j$ with all sums $H_{ij}=\varepsilon_i+\varphi_j$ distinct. Use the same
boundary energies before and after the contact with the interaction
off. For durations in a strictly positive sequence $t_k\downarrow0$ set
\[
 K_{kl,ij}(t)=(f_k\otimes g_l)R(t)(a_i\otimes b_j).
\]
Require mean conservation in each column and no increase in the
second moment on one full-support mixture $(w_{ij})$,
\begin{align}
 \sum_{kl} H_{kl}K_{kl,ij}(t)&=H_{ij},\label{eq:mean}\\
 \sum_{ij,kl}w_{ij}H_{kl}^2 K_{kl,ij}(t)
                 &\le\sum_{ij} w_{ij}H_{ij}^2 .\label{eq:moment}
\end{align}
These are tests of the carriers. An unobserved work source
compensating a change in their energies would not establish them.

\paragraph{Routes and calibration.}
Let $B$ and a fresh $B'$ have type $A$. Initialize an independent
flag in a pure state $\eta$ and apply a reversible coupling to
$BB'$ and the flag. A binary measurement on the output flag alone,
leaving the carriers untouched, induces the two branches
\begin{equation}\label{eq:routes}
          \lambda\,\id_{BB'},\qquad (1-\lambda)\mathsf S_{BB'},
                 \qquad 0<\lambda<1 .
\end{equation}
Here $\mathsf S$ is physical interchange. These are equalities on
correlated inputs as well, in particular with the retained signal as
spectator. The flag includes any ancillary registers not returned.
It has a nonnegative affine energy $k$ with unique zero $\eta$. On independent
copies of each matched pair $(b_j,b_j)$ and $(a_i,a_i)$, its final
mean energy before readout is zero. It suffices that the average vanish for one
choice of strictly positive weights on all matched pairs. This calibration may use a different
readout from the route test.

\paragraph{Composition conditions.}
For the claim about the pair dimension assume that $T_t$ placed
next to one untouched wire forms a continuous semigroup from the
identity on the full triple, with no requirement of surjectivity
there. For the conclusion on the entire theory, assume also that
for each type $X$ there exist a complement $X'$ and an actual
reversible identification $XX'\simeq A^m$ for some $m$, and impose either of the following conditions.
\begin{enumerate}
\item At unbounded output widths, preparations by independent
one-wire sources, contacts, permutations, discards and mixtures
span the state space linearly. Extra independent wires are allowed.
\item At every width, circuits of contacts, permutations, independent
fresh wires, discards, classical control and operations with at most
one input and one output wire separate states by their final local
readings. The only wires are copies of $A$, with classical
outcome labels for control.
\end{enumerate}

\begin{theorem}[Energy and replacement]\label{thm:replace}
Under the isolated assumptions and the tests of
Section~\ref{sec:grid} on energies and routes, at all $t\ge0$
\begin{align}
 T_t i(x\otimes b_j)&=i(P_{b_j}(t)x\otimes b_j),\notag\\
 T_t i(a_i\otimes y)&=i(a_i\otimes\widetilde P_{a_i}(t)y)
                       \qquad (x,y\in V),\label{eq:return}
\end{align}
where the retained actions on the isolated wire are restrictions
of continuous groups of base automorphisms. Repeating the collision with a fresh copy
of the same setting preserves the base norm of every input difference.
The independent blank $i(\omega\otimes\omega)$ is stationary,
$\ell''(0)=0$, and the wire has the complex density-matrix state space.

Continuity with one spectator as specified above implies $\dim V_2=n^2$.
With the remaining composition conditions the theory on the given
types has compatible complex tensor products, purification on copies
and exactly all finite quantum instruments, with every such instrument
actual. Conversely, for every $r\ge2$ ordinary complex quantum
theory on powers of $\C^r$ realizes all the hypotheses. The same
holds on a family of types satisfying the stated factor condition.
\end{theorem}

Here $P_b(t)$ and $\widetilde P_a(t)$ denote the marginal channels
after supplying and discarding the indicated setting. The statement
requires one suitable interaction. A fixed $r$ does not generate
all finite dimensions by taking tensor factors. For example, a
prime not dividing $r$ cannot divide any $r^m$. The energy tests
themselves supply a perfectly readable bit, since a one-outcome
measurement would contradict uniqueness on a nontrivial wire.

\subsection{An independent return experiment}\label{sec:energytest}

For this experiment retain just the isolated assumptions.
Lemma~\ref{lem:localgeometry} below gives the wire a simple Euclidean
Jordan algebra representation with trace inner product
$\langle\cdot,\cdot\rangle$, identity $e$, rank $r$ and
$\omega=e/r$. These data are inferred from the wire. Set
\[
       \beta=\frac{n-r}{r-1},\qquad T=n+\beta .
\]
The symbol $T$ without an index is a dimension constant.
Choose a signal port with equal probabilities and a setting on
the opposite port from a finite ensemble with positive weights and mean $\omega$.
The two ensembles may differ and need not be distinguishable.
Write $P$ locally for the resulting forward marginal channel
at time $t$. Independently prepare a pure signal $p$ from a finite
distribution matching the moments $\E p,\E pp^{\mathsf T}$ of the
invariant pure ensemble in \eqref{eq:design}.

Independence means a product preparation $i(p\otimes b)$ or
$i(a\otimes p)$, with no additional shared record. Store the used
apparatus and all its records. Apply a return
channel $Q$ with fresh equipment prepared independently of the
whole output, including the archive, conditional on the known
experimental settings. It may depend on the port,
setting and time. It has no access to the used apparatus or
its correlations, the identity of $p$ or a second specimen.
The same $P,Q$ act on the entire signal ensemble for the chosen
port, setting and time. At both boundaries use an affine signal energy
$h_p$ calibrated by
\begin{equation}\label{eq:gap}
 h_p(p)=0,\qquad h_p(x)\ge g(1-\langle p,x\rangle)
                   \quad(x\in\Omega_A),\qquad g>0 .
\end{equation}
Any selection or rotation of the energy reference is external
to $P,Q$ and counted in the expenditure. The boundary interaction
energy is off or assigned. Denote the initial minus final mean
energy of \emph{all} nonsignal systems by $\mathcal W(t)$. The
account includes the preparation controls, drive, clock, battery,
thermal systems and the archived records. Conservation with the
same boundary calibrations means
\begin{equation}\label{eq:budget}
                   \mathcal W(t)=\E_{P,p}\,h_p(QPp).
\end{equation}
Here $\E_P$ averages over the labelled port and setting, including
when distinct choices give the same $P$. We bound this net amount. Individual
work increments can have either sign. Their absolute values are
not summed. Return of a single pointer to its initial state gives
no upper bound on $\mathcal W$. For clarity write
\begin{equation}\label{eq:endpoint}
       \mathcal E(t)=g\,\E_{P,p}(1-\langle p,QPp\rangle).
\end{equation}
This is an endpoint statistic defined even without an energy
account. Under \eqref{eq:gap} and \eqref{eq:budget},
$\mathcal W(t)\ge\mathcal E(t)$, with equality for the exact gap
$h_p(x)=g(1-\langle p,x\rangle)$. Neither expression gives an
entropy production or a sum of operating costs.

\Needspace{14\baselineskip}
\begin{theorem}[Energy cost of independent return]\label{thm:energy}
Under the isolated assumptions and the independent return experiment,
\begin{equation}\label{eq:finite}
 \mathcal W(t)\ge \frac{g}{T}\,\E_P(1-|\det P|).
\end{equation}
Consequently,
\begin{equation}\label{eq:energy}
 \boxed{\displaystyle\quad 0\le -\ell''(0)\le\frac{4nT}{g}
          \liminf_{t\downarrow0}\frac{\mathcal W(t)}{t^2}.\quad}
\end{equation}
In particular $\mathcal W(t)=o(t^2)$ along a positive sequence tending to zero forces zero
curvature and a complex matrix wire. If $\mathcal W(t)=0$ on a
positive sequence tending to zero, each tested marginal channel
is a base automorphism at every duration. The ensembles of settings
and probes are fixed throughout. No regularity in $t$ is required
of the return channels.
\end{theorem}

The independent return experiment requires no exchange flag.
Theorem~\ref{thm:energy} alone makes no assertion that the pair
has product dimension. Its last two conclusions are distinguished
by the example in Section~\ref{sec:quartic}.

\section{What the marginal motions determine}\label{sec:localgeometry}

Here we use only the isolated contact and the hypotheses on its
marginal slopes. We write $C=C_A$. The distinction between limits on
$V$ and limits on a composite matters in the following argument.

\begin{lemma}[Local cone and rotations]\label{lem:localgeometry}
The wire has the state space of a simple Euclidean Jordan algebra. Thus $C$ is the cone of squares, $u=\tr_J$ is the Jordan
trace, and $\omega=e/r$ for the identity $e$ and rank $r$.
Every positive dual row is a limit of nonnegative multiples of
physical outcomes. In particular contracting either output of a
physical pair state with such a row gives a positive local vector.

The closed group $H$ generated by the marginal flows is compact,
connected and irreducible on $W$, with $\dim W>1$. It lies in the
closure of isolated channel actions. For the full connected Jordan
automorphism group $K_{\rm loc}$, each pair $g,h\in K_{\rm loc}$ admits
a joint lift $U$ on $V_2$ in the closure of rescaled products of
local events. It is positive and normalization preserving, with
\begin{equation}\label{eq:rotationlift}
           Ui=i(g\otimes h),\qquad \pi U=(g\otimes h)\pi .
\end{equation}
When $h=I$, the second event can be the identity throughout, and
likewise at the other port.
\end{lemma}

\begin{proof}
\emph{Infinitesimal operations.}
A compact spanning base has a compact automorphism group. Its points
include a basis, so the maps and their inverses are bounded, and
limits of inverse pairs are inverse pairs. Recurrence thus puts
$T_{-t}$ in the closure of positive powers of $T_t$ for each $t>0$.
Supplying a state $p$ and discarding that port after time $s/N$ gives
$I+(s/N)D_p+O(N^{-2})$ on the remaining wire, using the isolated
limit for $s<0$. Iteration with fresh settings yields $\exp(sD_p)$
in channel closure for either sign of $s$, and similarly for $E_p$.
Each flow and its inverse are positive and mass preserving, so
they act by base automorphisms. They generate a compact connected
group after closure.
It fixes $\omega$ and acts irreducibly on $W$. The dimension of
$W$ exceeds one, since in dimension one connected compact motions
fixing $\omega$ would be trivial, contrary to setting dependence.

Let $\mathcal Q$ be the closure of nonnegative multiples of local
events on $V$. Put
\[
   G=\{g\in\mathrm{GL}(V):g,g^{-1}\in\mathcal Q\}^{\circ},
       \qquad \fg=\operatorname{Lie}(G),
\]
where the superscript takes the identity component. This closed
subgroup of the cone automorphisms contains $H$ and the positive
scalings. For an interior state $p$ and a nonzero physical outcome
$f$, the conditioned map, divided by $f(p)$, is
\[
 I+\frac{t}{f(p)}X_{f,p}+O(t^2),\qquad
 X_{f,p}v=(f\otimes\id)A_0(p\otimes v).
\]
The same power limit at $t=sf(p)/N$ puts $\exp(sX_{f,p})$ in $G$
for real $s$ by recurrence on the pair
\cite[Sec.~2, Eq.~(2)]{orbit}. Thus $X_{f,p}\in\fg$, also for
arbitrary real $f,p$ by spanning. Slicing either port this way gives
$A_0\in\fg\otimes\fg$, by intersecting
$\fg\otimes\End(V)$ with $\End(V)\otimes\fg$.

\emph{Transitivity.}
After exchanging ports if needed, some $x,y\in W$ give $D_yx\ne0$
since all slopes annihilate $\omega$. Choose $f$ with
$uX_{f,x}y=fD_yx\ne0$. The row space $u\fg$ is $H$-invariant
by conjugation, contains $u$ by scaling and restricts onto $W^*$
by irreducibility. It is all of $V^*$, so $uG$ is open in the dual
interior by the submersion theorem. It is relatively closed as well.
If $ug_j$ converges to an interior row, eventually
$c u\le ug_j\le c'u$ in dual order, with $0<c<c'$. The upper bound
controls $g_j$ on a normalized basis, and the lower gives
$ug_j^{-1}\le u/c$. Take a convergent subsequence of inverse pairs
and use closedness in $\mathrm{GL}(V)$. Connectedness proves
$uG=\operatorname{int}C^*$. Discarding the output of the approximants
to $g$ and taking closures proves the dual-row assertion. For any
fixed joint state, testing the conditional vector against spanning
physical effects on the other wire gives convergent coordinates
by measuring those effects first. Closedness of $C$ gives positivity.

To transfer transitivity to $\operatorname{int}C$, consider the row
\[
   b(x)=-d_x\log\int_{C^*} e^{-a(x)}\,da
\]
with Lebesgue measure on the dual. Locally in the interior the
integrand decays uniformly exponentially in $\|a\|$. Thus $b(x)$
is the mean row for the normalized density and lies in the dual
interior. The Hessian of the log integral is its positive definite
covariance, so $b$ is injective. A change of variables gives
$b(gx)=b(x)g^{-1}$. Transitivity on rows now gives transitivity
on interior points.

\emph{An adjoint-stable group.}
The inequivalent irreducible summands $\R\omega,W$ for $H$ are the
only candidates for a proper nonzero $G$-invariant space. The open
primal and dual orbits exclude the line and hyperplane respectively.
Any commuting endomorphism acts by a scalar on the $H$-fixed line,
hence everywhere by irreducibility applied to the corresponding
eigenspace. The complexification is irreducible too. Otherwise an
invariant proper nonzero subspace and its conjugate have zero
intersection and full sum by real irreducibility. Multiplication
by $\ii$ and $-\ii$ on the two summands would give a commuting
real complex structure. Since $G$ is connected, the complexified
Lie algebra acts irreducibly.

Its solvable radical acts by scalars. Indeed triangularize the
radical by Lie's theorem. Its diagonal weights as a multiset are
preserved under $G$ by invariance of the characteristic polynomials.
Connectedness fixes each weight, so the bracket of the algebra
with the radical is an ideal of strictly upper triangular matrices.
Its common kernel is nonzero and invariant, hence the ideal vanishes.
Schur's lemma gives the claim. Thus $\fg$ is the sum of $\R I$
and a semisimple algebra.
Choose a Cartan decomposition of the latter whose compact part
contains $\operatorname{Lie}(H)$. This is possible by applying
Cartan's maximal compact subgroup theorem in the adjoint group
\cite[Thm.~44.15]{etingof}, since compact generators have zero trace.
For compact and noncompact parts $\mathfrak l,\mathfrak p$, average
a Hermitian metric over the simply connected compact group of the
compact real form $\mathfrak l+\ii\mathfrak p$ \cite{knapp}.
On restricting the real part to $V$, the two parts act by skew-
and self-adjoint operators, respectively. Thus $\fg$ and, by
connectedness, $G$ are adjoint-stable. The vector representing $u$
is $H$-fixed, hence a positive multiple of $\omega$. The full orbits
$uG$ and $G\omega$ therefore coincide under metric duality.
Taking closures proves self-duality.

\emph{Trace coordinates.}
Apply the symmetric cone theorem and the structure of Euclidean
Jordan algebras \cite[Chapters III--V]{fk}. The orthogonal cone
group fixes $\omega$, since its average of $\omega$ is interior
and fixed by $H$, hence proportional to $\omega$. We can take
$\omega$ as the initial Jordan identity, with the metric associative.
In the full cone Lie
algebra the self-adjoint part consists of multiplications
$J_s x=s\circ x$, and the skew part consists of derivations.
The algebra is simple since $H$ is connected and would fix the
identities of all simple factors separately.

Evaluation at the identity maps $\fg$ onto $V$ by primal
transitivity. Since derivations kill the identity and $\fg$ is
adjoint-stable, it contains every $J_s$. Their brackets span the
derivations. Indeed a derivation $D$ orthogonal to every bracket
in the Frobenius metric satisfies
\[
 0=\Tr(D[J_s,J_t])=\Tr([D,J_s]J_t)=\Tr(J_{Ds}J_t).
\]
Taking $t=Ds$ gives $Ds=0$ by self-adjointness. Hence
$K_{\rm loc}\subset G$. The associative metric on a simple algebra
is proportional to the trace metric. Since $u(\omega)=1$, $u$ is
initially $\tr_J/r$. Keeping the state vectors fixed, for the initial product
$\circ_0$ and trace $\tr_0$ set $x\circ y=(x\circ_0 y)/r$,
$e=r\omega$ and $\tr_J=\tr_0/r=u$. This is the transport by
$x\mapsto rx$ from the initial algebra. We henceforth use
$\langle x,y\rangle=\tr_J(x\circ y)$.

\emph{Lifting rotations.}
For local rescaled events $g_j\to g$ in isolated action, apply the
same events with an untouched second wire. On a normalized joint
input $z$ the output mass is $ug_j z_A$ by causality. These masses
are bounded on a normalized basis, so positivity and compactness
give a subsequential matrix limit. It preserves normalization.
The identities in \eqref{eq:rotationlift} for $h=I$ pass to this
limit by independence at the input and composition with product
outcomes at the output. Composing the two separate lifts gives the
claim. No invertibility of the lift on $\ker\pi$ has been used.
\end{proof}

\begin{lemma}[Form of the visible velocity]\label{lem:form}
Let $\mathfrak k$ be the algebra of Jordan derivations, and
$(s_j)_{j=1}^{n-1}$ an orthonormal basis of $W=e^\perp$. Then
\begin{equation}\label{eq:form}
 A_0=H_0\otimes I+I\otimes K_0+
      \sum_j(H_j\otimes J_{s_j}+J_{s_j}\otimes K_j)+S ,
 \qquad S\in\mathfrak k\otimes\mathfrak k ,
\end{equation}
where all $H_j,K_j$, including $H_0,K_0$, are in $\mathfrak k$.
Some term with $j\ge1$ is nonzero. Also $\ell'(0)=0$.
\end{lemma}
\begin{proof}
In $\fg=\mathfrak k\oplus J_V$, with $J_V=\{J_s:s\in V\}$, composition with $u$ annihilates
$\mathfrak k$ and sends $J_s$ to $\langle s,\cdot\rangle$.
Thus $(u\otimes u)A_0=0$ removes exactly the $J_V\otimes J_V$
component from the slice decomposition. Split $V=\R e\oplus W$
and use $J_e=I$. Only the indexed sum can change a marginal
velocity with the setting. Each term has a traceless factor since
derivations are skew, giving $\Tr A_0=\ell'(0)=0$.
\end{proof}

\section{From two marginal losses to the pair determinant}\label{sec:loss}

A single retained wire is easier to test than the full pair.
The comparison below uses the same contact in both orientations.
It does not require a model of the coordinates invisible to product
measurements.

Use the Jordan trace inner product and its tensor square. Let $r$ be
the rank and $d$ the common real dimension of an off-diagonal Peirce
space. Write
\[
 n=\dim V=r+dr(r-1)/2,\qquad \beta=dr/2,\qquad T=n+\beta=r(1+\beta).
\]
In particular $n-\beta>0$. Here $T$ is a dimension constant. For a
normalized setting $b$ on the second port and $a$ on the first put
\[
 P_b(t)x=(\id\otimes u)R(t)(x\otimes b),\qquad
 \widetilde P_a(t)y=(u\otimes\id)R(t)(a\otimes y).
\]
Their derivatives at zero are $D_b,E_a$. Define
\[
 q_b=-\left.\frac{d^2}{dt^2}\right|_0\log|\det P_b(t)|
      =-\Tr P_b''(0)-\|D_b\|_F^2
\]
and analogously $\widetilde q_a$. Here $\Tr$ is the real operator
trace and $\|\cdot\|_F$ the Frobenius norm. Both losses are nonnegative.
Indeed each marginal channel maps the normalized base into itself,
so the absolute determinant is at most one by volume comparison on
that base. The first derivative of the log determinant is zero since
the slope is skew. Average $q_b,\widetilde q_a$ over arbitrary finite
ensembles with respective means $\omega=e/r$, writing the averages
as $\bar q_1,\bar q_2$.

Set $\mathcal L=(W\otimes\R e)\oplus(\R e\otimes W)$. Denote the trace
of an orthogonal compression by a subscript, and put
\[
                       \Delta=-\Tr_{\mathcal L}(F-A_0^2).
\]
This definition uses the second derivative $F=R''(0)$ of the
observed path. Replacing it by $A_0^2$ would silently assume a
semigroup on the observed coordinates.

\begin{theorem}[Comparison of losses]\label{thm:loss}
Under the isolated contact assumptions,
\begin{equation}\label{eq:comparison}
 0\le\frac{n-\beta}{2}\Delta
       \le -\ell''(0)\le n\Delta\le n(\bar q_1+\bar q_2).
\end{equation}
If $d\ne2$, then $-\ell''(0)>0$. Thus zero curvature forces a
complex matrix wire. The last gap in \eqref{eq:comparison}, divided
by $n$, is a sum of variances at the chosen settings.
\end{theorem}

\begin{proof}
\emph{First derivative and variances.}
Use the expansion of Lemma~\ref{lem:form} with $(s_j)$ orthonormal
in $W$, and abbreviate
\[
 S_0=\|H_0\|_F^2+\|K_0\|_F^2,\qquad
 M=\sum_{j\ge1}(\|H_j\|_F^2+\|K_j\|_F^2),\qquad D=\|S\|_F^2 .
\]
Dependence of a marginal slope on the setting gives $M>0$.
For $s\in W$ diagonal in a frame with eigenvalues $s_i$, the
eigenvalues of Jordan multiplication $J_s$ are $s_i$ and
$(s_i+s_j)/2$ on the corresponding diagonal and pair spaces.
Hence $\Tr J_s=0$ and
$\|J_s\|_F^2=(1+d(r-2)/4)\|s\|^2=(n/r-\beta/2)\|s\|^2$.
The skew summands in $A_0$ are orthogonal. The symmetric term $S$
annihilates $\mathcal L$. Applying the expansion to unit vectors
with one factor $e/\sqrt r$ gives
\begin{equation}\label{eq:twotraces}
 -\Tr A_0^2=nS_0+(n/r-\beta/2)M-D,\qquad
 -\Tr_{\mathcal L} A_0^2=S_0+M/r .
\end{equation}

Use an orthonormal basis $(R_\mu)$ of the derivations in the Frobenius
inner product. Write $D_b=H_0+\sum_\mu\langle h_\mu,b\rangle R_\mu$
and $E_a=K_0+\sum_\mu\langle k_\mu,a\rangle R_\mu$, with $h_\mu,k_\mu$
traceless. These are the coefficients of the same interaction terms
in the new basis, so $\sum_\mu(\|h_\mu\|^2+\|k_\mu\|^2)=M$.
Averaging $\Tr P_b''(0)$ replaces $b$ by $e/r$ and gives the trace
of $F$ on $W\otimes\R e$, as the mass row of the derivative is zero.
The exchanged trace gives the other summand. Define
$\operatorname{Var}_b(h)=\langle h\circ h,b\rangle-\langle h,b\rangle^2$,
nonnegative by spectral decomposition. The average of the first
term is $\|h\|^2/r$. Subtracting the averaged squared slopes yields
\begin{equation}\label{eq:variance}
 \bar q_1+\bar q_2-\Delta=
  \sum_\mu\big(\E_b\operatorname{Var}_b(h_\mu)+
                 \E_a\operatorname{Var}_a(k_\mu)\big).
\end{equation}

\emph{Second derivative and probabilities.}
Take independent primitive idempotents $p,q$ with the distribution
invariant under the connected Jordan automorphisms. The spectral
and frame theorems \cite[Chapters III--V]{fk} give transitivity on
frames. The action on $W$ is irreducible, since an invariant subspace
containing a nonzero diagonal vector contains the traceless diagonal
space by frame permutations, and then all its translates. Let $\Pi_p$
be the projection onto the Peirce $1/2$-space at $p$. As $\|p\|=1$
and $\rank\Pi_p=d(r-1)$, taking traces on $W$ gives
\begin{equation}\label{eq:design}
 \E p=e/r,\qquad
 \E pp^{\mathsf T}=\tfrac1r\operatorname{proj}_{\R e}
              +\tfrac1T\operatorname{proj}_W,\qquad
 \E\Pi_p=\tfrac{2\beta}{T}\operatorname{proj}_W .
\end{equation}
Put $p_0=p$, $p_1=e-p$ and similarly for $q$. Write
\[
 d_{ij}=\langle p_i\otimes q_j,F(p\otimes q)\rangle,\qquad
 a=\E(d_{10}+d_{01}),\quad b=\E d_{11}.
\]
The three terms with $(i,j)\ne(0,0)$ are nonnegative because the
respective scalar paths start at a minimum of zero. All four sum
to zero. From here through the proof $a,b$ refer to these averages.
By \eqref{eq:design}, $I=\E[(np-\beta(e-p))p^{\mathsf T}]$.
Tensoring two such identities and eliminating $d_{00}$ gives
the first equality below,
\begin{equation}\label{eq:secondtraces}
 -\Tr F=nT a+(n-\beta)T b,\qquad
 -\Tr_{\mathcal L}F=T(a+2b).
\end{equation}
For the second, $\E(d_{10}+d_{11})=
-\E\langle p\otimes e,F(p\otimes e/r)\rangle$ by normalization.
The scalar component in the second moment vanishes against the
mass row. Exchange the ports and add.

\emph{Conditioning.}
For a twice differentiable path $z(t)$ in the wire cone, positive
for both signs of time and with $z(0)=\mu p$, $\mu>0$, one has
\begin{equation}\label{eq:costpeirce}
 \langle e-p,z''(0)\rangle\ge\|\Pi_p z'(0)\|^2/\mu .
\end{equation}
Complete $p$ to a frame. For a complementary member $c$ and a unit
vector $v$ in the $p,c$ pair space, the Peirce rules show that
\[
 c_\theta=\cos^2\theta\,c+\sin^2\theta\,p+
                     \sqrt2\sin\theta\cos\theta\,v
\]
is an idempotent of trace one. The quadratic coefficient of
$\langle c_{\alpha t},z(t)\rangle$ is
$\langle c,z''(0)\rangle/2+\sqrt2\alpha\langle v,z'(0)\rangle+
\mu\alpha^2\ge0$. Minimize in $\alpha$, maximize the resulting bound
over $v$ and sum over $c$.

For the input $p\otimes q$ condition the second output on the
positive row $q$ using product positivity. The first output starts
at $p$ and its projected tangent is
$H_0p+\sum_j\langle s_j,q\rangle H_jp$. Apply
\eqref{eq:costpeirce} and average by \eqref{eq:design}, then add
the exchanged estimate. This gives
\begin{equation}\label{eq:singlecost}
                          T^2 a\ge TS_0+M .
\end{equation}
To estimate $b$, identify
$Z=(\Pi_p\otimes\Pi_q)A_0(p\otimes q)$ with a linear map from the
second tangent space to the first by contraction. Use the preceding
$c_\theta$ with $q$ in place of $p$, choosing $c$ in a frame
completing $q$. Conditioning the second output on $c_\theta$ gives
initial value $\sin^2\theta\,p$ and projected tangent
$\sqrt2\sin\theta\cos\theta\,Zv+O(\sin^2\theta)$. Indeed,
$J_s q=\langle s,q\rangle q+\Pi_q s/2$ and a derivation sends $q$
into its tangent space. Apply \eqref{eq:costpeirce} and take
$\theta\downarrow0$. With $V_{qc}$ the corresponding pair space,
\begin{equation}\label{eq:operatorcost}
 d_{11}\ \ge\ 2\sum_{c\ne q}\|Z|_{V_{qc}}\|_{\rm op}^2
            \ \ge\ (2/d)\|Z\|_F^2 .
\end{equation}
The first inequality follows by maximizing over $v$ in each
$V_{qc}$ separately. If $Z$ has rank at most one the first bound
is $2\|Z\|_F^2$.

For any derivation $H$, $\E\|Hp\|^2=\|H\|_F^2/T$ and
$\E\langle Hp,\Pi_p s\rangle=\langle H\omega,s\rangle=0$.
Thus the two orientations of the interaction and the symmetric
term in $Z$ are orthogonal in mean square. By polarization of
these identities and \eqref{eq:design},
\[
          T^2\E\|Z\|_F^2=\beta M/2+D .
\]
For example $H\otimes J_s$ contributes
$\E\|Hp\|^2\,\E\|\Pi_q s\|^2/4$ before scaling by $T^2$.
Hence $T^2b\ge\beta M/2+D$ for $d=2$, and
$T^2b\ge\beta M+2D$ for $d=1$.

\emph{The estimate when $d>2$.}
We prove $T^2b\ge\beta M+2D$ here as well. The first bound in
\eqref{eq:operatorcost} gives this immediately for each simple
tensor in $\mathfrak k\otimes J_W$, $J_W\otimes\mathfrak k$ or
$\mathfrak k\otimes\mathfrak k$, with $J_W=\{J_s:s\in W\}$.
To add the estimates one needs an invariant quadratic form, since
a sum of rank-one maps may have higher rank.

Take the compact semigroup of all positive mass-preserving pair maps $Y$
satisfying $Yi=i(g\otimes h)$ and $\pi Y=(g\otimes h)\pi$ for some
$g,h\in K_{\rm loc}$. These relations are closed by compactness of
$K_{\rm loc}$, and the pair maps are bounded on a spanning base.
Lemma~\ref{lem:localgeometry} gives lifts for all $g,h$.
An idempotent $E$ of minimum rank exists. Indeed for a minimum-rank
member a subsequence of its positive powers tends to an idempotent,
by boundedness, simultaneous recurrence on the peripheral spectrum
and decay on the other blocks. The induced local rotations are idempotent and therefore both equal
to the identity. Thus $Ei=i$ and $\pi E=\pi$.
On $U=\im E$ the maps $EY|_U$ form a compact group covering
$K_{\rm loc}\times K_{\rm loc}$. They are invertible by minimum rank
of $E$ applied to $EYE$, and a compact semigroup of invertibles
contains the inverses by recurrence.

On the cone $EC_{AA}=U\cap C_{AA}$, the generator $L_U=EL|_U$ gives
normalized automorphisms, since $(ET_{t/j}|_U)^j\to e^{tL_U}$ for
both signs of $t$ using the isolated inverse. The derivative on
products is still $A_0$. The difference between the original and
compressed second derivatives is the second derivative of the path
$\pi e^{-tL_U}ET_t i$, which is positive on products against product
rows and starts at the identity with zero derivative because
$ELi=L_U i$. In fact, expansion gives
$F-\pi L_U^2 i=\pi L(I-E)Li$. Its $11$ coefficient is nonnegative,
so compression can only decrease $b$.

Let $\mathcal A$ be the span of the conjugates of $L_U$ under this
compact group. Each $G\in\mathcal A$ generates normalized automorphisms
on $U$, by the Lie algebra property. The mean $11$ coefficient
$b(G)$ for $\pi e^{tG}i$ is an invariant nonnegative quadratic form.
Indeed if $R=EY|_U$ covers $Z=g\otimes h$, then
$\pi R G^j R^{-1} i=Z(\pi G^j i)Z^{-1}$ for $j=1,2$.
The product distribution and the complementary tests transform
together under $Z$. Orthogonality on $U$ is unnecessary.
On the image of $G\mapsto\pi G i$ take the minimum of $T^2 b(G)$
over each fibre. This too is an invariant nonnegative quadratic form.
Indeed write $T^2 b(G)=\|BG\|^2$ for a linear $B$ and project $BG$
orthogonally off the image under $B$ of the kernel of the visible
map. The projected vector depends linearly only on $\pi G i$.

We detail the representation fact needed for this minimum.
For $d>2$ the action of $K_{\rm loc}$ on $W$ has scalar commutant.
In a frame, the derivations $[J_v,J_w]$ with $v,w$ in one pair space
fix the frame and act on that space as
$z\mapsto(\langle w,z\rangle v-\langle v,z\rangle w)/2$.
Thus the fixed space of the pointwise frame stabilizer is diagonal.
An intertwiner on $W$ preserves the traceless diagonal space and
commutes there with frame permutations, so is scalar there and
hence everywhere by diagonalization. This proves absolute
irreducibility. The Lie algebra $\mathfrak k$ acts faithfully on $W$
and has zero centre since a central element would be a skew scalar.
Its compact simple ideals are mutually inequivalent absolutely
irreducible adjoint modules. None is equivalent to $W$, since
faithfulness would then force $\dim\mathfrak k=n-1$. In fact the
frame orbit has dimension $n-r$. Differentiating the frame equations
gives opposite variations in each pair space, and $[J_v,J_{p_i}]$
for $v\in V_{ij}$ realizes $v/4,-v/4$ there. The frame stabilizer
has dimension at least $\lfloor r/2\rfloor d(d-1)/2>r-1$ using
the rotations above on disjoint pairs, each acting trivially on
the other selected pairs.

The visible image is contained in the five local, interaction and
symmetric summands of Lemma~\ref{lem:form}. Splitting $\mathfrak k$
into simple ideals gives inequivalent absolutely irreducible
modules, since the ordered factors belong to the two independent
groups and each site has distinct trivial, $W$ and adjoint types.
Consequently the image is a sum of whole such modules and the
minimum form is orthogonal across them and scalar on each for the
coefficient norm in $M$ or $D$. On each interaction or symmetric
module present, test one nonzero simple tensor. Its preimages all
satisfy the rank-one bound of \eqref{eq:operatorcost}. This gives
the desired coefficients $\beta$ and $2$ on the entire corresponding
modules. The local modules contribute nonnegatively. Applying the
bound to $L_U$ and then removing the compression proves the claim.

\emph{Conclusion.}
Set $a_*=a-S_0/T-M/T^2$ and $b_*=b-\beta M/(2T^2)$.
We have $a_*\ge0$ and $T^2b_*\ge D$, strictly for the second
inequality when $d\ne2$ since $M>0$. Substitution in
\eqref{eq:twotraces} and \eqref{eq:secondtraces} gives
\[
 \Delta=T(a_*+2b_*),\qquad
 -\ell''(0)=nT a_*+(n-\beta)T b_*+D .
\]
The gap to the upper bound $n\Delta$ is $T^2b_*-D$.
The gap above $(n-\beta)\Delta/2$ is $T^2a_*/2+D$.
This proves \eqref{eq:comparison} with \eqref{eq:variance} and
establishes strict loss in the noncomplex cases. The classification
of simple Euclidean Jordan algebras \cite{fk} identifies $d=2$
with the complex Hermitian matrices, including the rank-two case.
\end{proof}

\subsection{The motion at equality on a matrix wire}\label{sec:equality}

Suppose the one-wire space is $V=\Herm_r(\C)$ in trace coordinates,
$r\ge2$. Identify the product coordinates with $\Herm_{r^2}(\C)$.
Only positivity against product tests is known for joint states.
Write $\Theta$ for transpose on the second factor,
$\mathcal D_H X=-\ii[H,X]$ and $J_H X=(HX+XH)/2$.

\begin{lemma}[Agreement at product zeros]\label{lem:equality}
For any infinitesimal automorphism $Y$ of the isolated pair base put
\[
 R_Y(t)=\pi e^{tY}i,\quad A_Y=\pi Yi,\quad F_Y=\pi Y^2i,\quad
 Q(Y)=-\Tr(F_Y-A_Y^2).
\]
The quadratic form $Q$ is positive semidefinite. If $Q(Y)=0$, then
$A_Y$ or $\Theta A_Y\Theta$ is a Hamiltonian commutator. In the case
$Y=L$ the Hamiltonian has a nonzero interaction term. At equality,
for rank-one projectors $p,q,p',q'$ with $\Tr(p'p)\Tr(q'q)=0$,
\begin{equation}\label{eq:orthagree}
 \Tr\!\left[(p'\otimes q')\big(R_Y(t)-e^{tA_Y}\big)(p\otimes q)\right]
      =O(t^3).
\end{equation}
This estimate also holds for smoothly varying projectors through
those four initial values.

More generally take any real analytic path $R_Y(t)$ on the product
coordinates with $R_Y(0)=I$, preserving trace and nonnegative on
product inputs against positive product rows for both signs of $t$
near zero. With $A_Y=R_Y'(0)$ and $F_Y=R_Y''(0)$,
the scalar $Q[R_Y]=-\Tr(F_Y-A_Y^2)$ is nonnegative, and
the commutator alternative and
\eqref{eq:orthagree} still hold at equality.
\end{lemma}

\begin{proof}
The flow of $Y$ need not be physically available. Its compression
preserves trace and is positive against product tests on product inputs
for both signs of time by Lemma~\ref{lem:localgeometry}. Consider any path
with these properties. At an interior setting $p$ and nonzero
positive row $f$, the conditional map on the other wire divided by
$f(p)$ is cone positive and starts at the identity. For a conditional path $B(t)$, Euler products
$B(\pm s/N)^N\to e^{\pm sB'(0)}$ give positive inverse pairs. By spanning, every slice of $A_Y$ belongs to the
full cone Lie algebra. Trace preservation now removes the double
multiplication component as in Lemma~\ref{lem:form}. Hence the expansion
\eqref{eq:form} and the matrix case of the trace comparison apply,
allowing $M=0$. Use their notation with $A_Y,F_Y$ replacing $A_0,F$.
For $p=xx^*$ and
$q=yy^*$ write
\[
 A_Y(p\otimes q)=h\otimes q+p\otimes k+Z,\qquad
 Z=(\Pi_p\otimes\Pi_q)A_Y(p\otimes q),
\]
where $h,k$ are the two marginal tangents. Since $n=r^2$, $\beta=r$,
$T=r(r+1)$, the trace identities give
\begin{align*}
 Q[R_Y]={}&nT\,\E(d_{10}+d_{01}-\|h\|^2-\|k\|^2)\\
        &+(n-r)T\,\E(d_{11}-\|Z\|^2)
                +\frac{2r}{r+1}\|S\|_F^2 .
\end{align*}
Here the norm of $Z$ is its Hilbert--Schmidt norm. Both integrands are pointwise nonnegative by the conditional bounds,
including \eqref{eq:operatorcost} with
Peirce dimension two. At equality $S=0$ and all bounds are attained
for every $p,q$ by continuity and full support.

For unit $x'\perp x$, $y'\perp y$, use juxtaposition for tensor products
of vectors and set
\[
 u_1=\langle x'y'|Z|xy\rangle,\qquad
 u_2=\langle x'y|Z|xy'\rangle .
\]
For a smooth positive matrix path $C(t)$ through $\mu p$, $\mu>0$,
the minor on $x,x'$ gives
\[
 \langle x'|C''(0)|x'\rangle
 \ge 2|\langle x'|C'(0)|x\rangle|^2/\mu .
\]
Indeed the complementary diagonal has a minimum at zero.
Condition $R_Y(t)(p\otimes q)$ on the second-site projector of
$\sqrt{\epsilon}\,y+e^{\ii\phi}\sqrt{1-\epsilon}\,y'$.
Then $\mu=\epsilon$ and the off-diagonal derivative divided by
$\sqrt\epsilon$ tends to $e^{-\ii\phi}u_1+e^{\ii\phi}u_2$.
Optimizing the phase yields
\[
 \langle x'y'|F_Y(p\otimes q)|x'y'\rangle
                   \ge 2(|u_1|+|u_2|)^2.
\]
Over complementary orthonormal bases the left sides sum to $d_{11}$
and $2(|u_1|^2+|u_2|^2)$ sums to $\|Z\|^2$, since both tensor
factors of $Z$ are off diagonal. Hence $u_1u_2=0$ on every pair
of orthonormal two-frames.

Local Jordan derivations are commutators $\mathcal D_H$ with $H$
traceless Hermitian. Indeed Jordan automorphisms preserve primitive
projectors and their trace pairings, so Wigner's theorem \cite{barg}
gives conjugation by unitaries along the identity component.
In Lemma~\ref{lem:form} write $H_j=\mathcal D_{P_j}$,
$K_j=\mathcal D_{Q_j}$ and put
\[
 M_\pm=\tfrac12\sum_{j\ge1}(P_j\otimes s_j\pm s_j\otimes Q_j).
\]
The interaction part is $\mathcal D_{M_+}+\Theta\mathcal D_{\Theta M_-}\Theta$,
since $\mathcal D_{P\otimes Q}=\mathcal D_P\otimes J_Q+J_P\otimes\mathcal D_Q$
and the transpose convention reverses the second summand. Thus
\[
 u_1=-\ii\langle x'y'|M_+|xy\rangle,\qquad
 u_2=-\ii\langle x'\bar y'|\Theta M_-|x\bar y\rangle .
\]
These functions are real analytic on a connected space, the product
of two complex frame manifolds, each a unitary orbit. One must vanish
identically. The matrices $xx'^*$ with $x\perp x'$ span the complex
traceless matrices, by taking off-diagonal units and the pairs
$(e_a\pm e_b)/\sqrt2$ for diagonal differences. Both interaction
matrices have zero partial traces. Hence $M_+=0$ or $M_-=0$.
Local commutators remain local in either convention. A purely local
sum for $L$ would contradict dependence of a marginal slope on the
setting.

Finally, the comparison path $e^{tA_Y}$ has the same first derivative,
is positive on product tests of product inputs and has zero trace defect.
The calculation above therefore gives the same $d_{10},d_{01},d_{11}$
for it. Suppose $p'\perp p$ and $\Tr(q'q)>0$. Conditioning the comparison
path on $q'$ gives a positive multiple of a rank-one projector near
zero, since contracting a pure vector with a vector gives a vector
in either transpose convention. Its minor bound is attained. The
actual conditional has the same value and derivative, so the pairing
of $F_Y-A_Y^2$ in \eqref{eq:orthagree} is nonnegative. This extends
to $q'\perp q$ by continuity. Summing over bases of $x^\perp$ and the
whole second site gives zero by agreement of $d_{10}$ and $d_{11}$.
Each summand vanishes. Exchange the two sites for the other case.
Taylor expansion proves \eqref{eq:orthagree}, also for moving tests
and inputs since the map difference already starts at order two.
\end{proof}

\section{The energy of an independent return}\label{sec:account}

An ensemble as in Section~\ref{sec:energytest} can be chosen with
at most $n(n+1)/2$ pure inputs. Indeed $pp^{\mathsf T}$ has trace
one and maps $e$ to $p$. Carath\'eodory's theorem applied to the
compact set of these matrices gives the stated count and both
moments. Alternatively take the orbit of any pure state under $H$
from Lemma~\ref{lem:localgeometry}. Its invariant mean is $\omega$
and its centred second moment is scalar on $W$ by irreducibility,
with trace $1-1/r$. The same finite quadrature applies. This
argument uses preparability of states, without requiring all
elements of $H$ as physical gates. The availability
of the energy calibrations in \eqref{eq:gap} is a separate hypothesis.

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
For a positive mass-preserving map $B$ on $V$, use \eqref{eq:design}
and $T(1-1/r)=n-1$ to obtain
\begin{equation}\label{eq:fidelity}
 \E_p(1-\langle p,Bp\rangle)
       =1-\frac1r-\frac{\Tr_W B}{T}
       =\frac{n-1-\Tr_W B}{T}.
\end{equation}
For complex quantum channels this is the usual average fidelity
formula \cite{nielsen,inverse}. Here the scalar diagonal entry of
$B$ is one even if $B\omega\ne\omega$. For the matrix-cone
determinant bound and its equality case see also
\cite[Theorem~2]{wolf}.
Let $\lambda_\nu$ be the eigenvalues of $B|_W$ counted with
multiplicity. Powers of $B$ are bounded on the spanning compact
base, so $|\lambda_\nu|\le1$. Thus
\[
 n-1-\Tr_W B
    \ge\sum_\nu(1-|\lambda_\nu|)
    \ge 1-\prod_\nu|\lambda_\nu|=1-|\det B|.
\]
The second inequality follows by telescoping the product. Apply
this to $B=QP$ for each fixed choice of port and setting. The
independence requirement permits averaging over the same $p$ in
\eqref{eq:fidelity}. Since $|\det Q|\le1$, calibration and the full account give
$\mathcal W(t)\ge\mathcal E(t)\ge (g/T)\E_P(1-|\det P|)$,
proving \eqref{eq:finite}.

At zero time $P_b(0)=I$ and $\Tr D_b=0$, so
$1-|\det P_b(t)|=q_b t^2/2+O(t^3)$, and similarly in the opposite
orientation. The finite ensembles and equal port weights yield
\begin{equation}\label{eq:factor}
 \liminf_{t\downarrow0}\frac{\mathcal W(t)}{t^2}
              \ge\frac{g}{4T}(\bar q_1+\bar q_2).
\end{equation}
The same lower bound holds with $\mathcal E$ in place of
$\mathcal W$. The comparison and field assertions in Theorem~\ref{thm:loss}
now prove \eqref{eq:energy} and the subquadratic conclusion.

If the left side of \eqref{eq:finite} vanishes at a tested time,
each positive-weight forward determinant has modulus one. These
determinants are positive near zero and real analytic, since only
the forward contact enters them. A sequence accumulating at zero
therefore makes each determinant identically one. The image of the
normalized base is a compact convex subset of equal volume, hence
the whole base.
\end{proof}

\begin{corollary}[A threshold from the marginal velocities]\label{cor:threshold}
For an orthonormal basis $(s_j)$ of $W$ in trace coordinates put
\[
 M=\sum_j\big(\|D_{s_j}\|_F^2+\|E_{s_j}\|_F^2\big)>0.
\]
Every noncomplex candidate under the assumptions of
Theorem~\ref{thm:energy} satisfies
\begin{equation}\label{eq:threshold}
           \liminf_{t\downarrow0}\frac{\mathcal W(t)}{t^2}
                     \ \ge\ \frac{g\beta}{4T^2}\,M .
\end{equation}
\end{corollary}
\begin{proof}
The quantity $M$ is exactly the squared interaction coefficient
in the proof of Theorem~\ref{thm:loss}, by contracting
\eqref{eq:form} on a traceless setting. For $d\ne2$ that proof gives
$T^2 b_*\ge\beta M/2+2D$ and $a_*\ge0$, hence
$\Delta=T(a_*+2b_*)\ge\beta M/T$. Combine \eqref{eq:variance}
and \eqref{eq:factor}.
\end{proof}

Thus in the specified trace calibration a strict gap below
\eqref{eq:threshold} suffices for field selection. The ratio to $M$
is unaffected by a common change of time unit. This comparison
concerns the limiting coefficient. Any use of finite observations
would have to control the extrapolation and calibration errors.

\paragraph{A test without a rank estimate.}
The dimension and the rank together already determine $d$. To
avoid using the rank in the threshold, evaluate the marginal slopes
with the calibrated probe ensemble itself serving as settings.
Let
\[
 S_{\rm vel}=-\E_p\Tr\big[(D_p-D_\omega)^2+(E_p-E_\omega)^2\big],
 \qquad r_{\max}=\left\lfloor\frac{\sqrt{1+8n}-1}{2}\right\rfloor .
\]
Skewness and \eqref{eq:design} give $S_{\rm vel}=M/T>0$.
Since $d\ge1$ implies $r\le r_{\max}$, every noncomplex candidate
satisfies
\begin{equation}\label{eq:rankfree}
 \liminf_{t\downarrow0}\frac{\mathcal W(t)}{t^2}
 \ge\frac{g\,S_{\rm vel}}{4(r+2/d)}
 \ge\frac{g\,S_{\rm vel}}{4(r_{\max}+2)} .
\end{equation}
The last expression uses ordinary operator traces, which are
basis independent. The gap and moment calibrations remain necessary
hypotheses for this test.

\paragraph{What is calibrated.}
If a trace scale is unavailable, one can also express the gap
test in measured affine coordinates. Let $C_p$ denote the covariance
matrix of the probe ensemble on $W$ in any basis. By \eqref{eq:design}
it is invertible. Put
\[
 z_p(x)=1-\frac{(p-\omega)^{\mathsf T} C_p^{-1}(x-\omega)}{n-1}
       =\frac{T}{n-1}(1-\langle p,x\rangle).
\]
The first expression is invariant under changes of basis. The second
follows by evaluating it in trace-orthonormal coordinates. If
$h_p(p)=0$ and $h_p(x)\ge G z_p(x)$ with $G>0$, substitute
$g=GT/(n-1)$ in the bounds. The factor in \eqref{eq:energy} becomes
$4n(n-1)/G$, and a noncomplex wire must have quadratic coefficient
at least
\[
 \frac{G\beta S_{\rm vel}}{4(n-1)}
 \ \ge\ \frac{G(n-r_{\max})S_{\rm vel}}
                  {4(n-1)(r_{\max}-1)} .
\]
This rescaling removes the need to input a rank for the gap.
The assumption on the probe moments is still essential.

\paragraph{The roles of settings and probes.}
If both setting ensembles also have the probe moments, the average
squared slope variations in the two roles sum to $S_{\rm vel}$.
Thus \eqref{eq:variance} gives $\bar q_1+\bar q_2-\Delta
=M/r-S_{\rm vel}=\beta S_{\rm vel}$. In this special case
\eqref{eq:factor} gives a positive floor $g\beta S_{\rm vel}/(4T)$
even for complex wires, and twice that floor for noncomplex wires.
This does not obstruct Theorem~\ref{thm:replace}. Its energy
settings are required to average to $\omega$, with no requirement
that their second moment agree with the probes.

\paragraph{The best quadratic signal deficit.}
For the exact gap calibration $h_p(x)=g(1-\langle p,x\rangle)$
consider just the right side of \eqref{eq:budget}. Given the setting
$b$, take $Q_t=\exp(-tD_b)$, or approximate its isolated action to
$o(t^2)$ by actual channels using Lemma~\ref{lem:localgeometry}.
Then
\[
 Q_tP_b(t)=I+\tfrac12t^2(P_b''(0)-D_b^2)+o(t^2).
\]
Equation~\eqref{eq:fidelity} and its exchanged version give equality
in \eqref{eq:factor} for this signal deficit. The return does not use
$p$. This optimization concerns a boundary functional. A particular
physical realization must also realize the account \eqref{eq:budget}
before the same equality can be asserted for its net energy delivery.

\section{From boundary tests to complete return}\label{sec:replace}

\begin{lemma}[Replacement of a calibrated marginal]\label{lem:replace}
Assume the route identities \eqref{eq:routes} with one spectator
and the flag calibration at a single matched pair $(b,b)$. Every
state $z$ on $AB$ with marginal $z_B=b$ satisfies
$z=i(z_A\otimes b)$.
\end{lemma}
\begin{proof}
Supply an independent $B'$ in state $b$ and initialize the flag.
The input on $BB'$ is the matched pair, so causality fixes the
final flag marginal to $\eta$. For any outcome $h$ of a joint
measurement on $ABB'$, the conditional flag substate is
$\Pr(h)\eta$ by purity. Since the route test acts on the flag alone,
interchange gives $\Pr(h,d)=\Pr(h)f_d(\eta)$ for either route effect
$f_d$. Both routes have positive probability. The conditional states
on $ABB'$ therefore agree on every $h$ and hence coincide by separation. By \eqref{eq:routes} these states are the original
$z_{AB}$ with an independent $b_{B'}$, and that preparation with
$B,B'$ exchanged. Discarding $B'$ proves the identity.
\end{proof}

A pure marginal can coexist with joint records in other
operational theories \cite[Sec.~V]{simplicial}. In Lemma~\ref{lem:replace}, purity of the flag first gives
independence of the two measurement records. We require no
general principle of no information without disturbance
\cite[Theorem~1]{nodisturb}. The physical swap identifies the states, including
any coordinates invisible to product effects. Calibrating both
routes only on independent carriers would not justify this step. A coin deciding whether to exchange
devices would give the branches alone. The additional test concerns
the physical state of the record. It suffices to measure the flag
in separate runs. For example, suppose the boundary energies add
and are conserved. On a matched pair the unconditioned carrier
state is unchanged by \eqref{eq:routes}. Zero mean delivery by
the remaining registers then establishes the flag calibration.

\paragraph{A finite-resolution version.}
Suppose the flag itself has a Jordan state space in trace coordinates
with identity $e_F$ and $k(w)\ge g_F(1-\langle\eta,w\rangle)$ for $g_F>0$.
Let its final energy on the matched input be at most $\delta$.
For the route effect $f$ let $f_0$ denote its component perpendicular
to $e_F$. With exact branches, every binary outcome $a$ on $AB$ obeys
\begin{equation}\label{eq:flagerr}
 \lambda(1-\lambda)|a(z)-a(i(z_A\otimes b))|
                  \le \|f_0\|\sqrt{\delta/(2g_F)} .
\end{equation}
Indeed, measure $a$ after the coupling and ignore $B'$. For its
random result $d\in\{0,1\}$ let $w_d$ be the conditional flag
state. Since $\|w_d\|\le1$ and $\|\eta\|=1$,
$\E\|w_d-\eta\|^2\le 2\delta/g_F$. The covariance of $d$ with
the first route indicator equals its covariance with
$\langle f,w_d\rangle$. Subtracting the constant $\langle f,\eta\rangle$
and using $\operatorname{Var}(d)\le1/4$ gives the bound by
Cauchy--Schwarz. Computing the same covariance from the two
conditional branches gives the left side in absolute value.

\begin{lemma}[Energy grid]\label{lem:grid}
Under the boundary energy tests, the marginal of a device supplied
in a sharp setting is unchanged at all times, for every normalized
input on the other port.
\end{lemma}
\begin{proof}
Each column of the transition table sums to one. By
\eqref{eq:mean} and \eqref{eq:moment}, at each tested duration
\[
 \sum_{ij,kl} w_{ij}K_{kl,ij}(t)(H_{kl}-H_{ij})^2
    =\sum_{ij,kl}w_{ij}K_{kl,ij}(t)H_{kl}^2
                   -\sum_{ij}w_{ij}H_{ij}^2\le0 .
\]
All summands on the left are nonnegative. Distinct sums and positive
weights give the identity table. Analyticity extends it to all
durations. Fix $b_j$ and mix the inputs $a_i$ to $\omega$. Every
different second outcome has zero probability. Every normalized $x$
occurs with positive weight in some decomposition of the interior
state $\omega$. Positivity forces the same zeros on $x\otimes b_j$.
The outcome $j$ identifies its unique certain state. Exchange the
roles for the other marginal.
\end{proof}

\begin{proof}[Proof of the isolated conclusions of Theorem~\ref{thm:replace}]
Apply Lemma~\ref{lem:replace} to the marginals just identified.
This gives \eqref{eq:return} by linearity. Each indicated subspace
is invariant, so the retained maps are semigroups with generators
$D_{b_j}$ and $E_{a_i}$. Inverses of the isolated contact are limits
of positive powers, preserving the same slices. The marginal maps
are therefore onto, and the corresponding groups preserve the base
norm
\[
      \|v\|_{\rm base}=\inf\{u(x)+u(y):x,y\in C_A,\ x-y=v\}
\]
by transporting the decompositions in both directions. The maps
fix $\omega$, so averaging the settings proves stationarity of
$i(\omega\otimes\omega)$. Consequently $\det P_{b_j}(t)=\det\widetilde P_{a_i}(t)=1$
by volume preservation and continuity from zero. Thus all losses
$q_{b_j},\widetilde q_{a_i}$ vanish. Theorem~\ref{thm:loss} gives zero
curvature and a complex wire.
\end{proof}

\subsection{The controls supplied by the sharp settings}

\begin{lemma}[Positive times suffice]\label{lem:positive}
If a dense semigroup of words in $\PU(h)$, $h\ge2$, contains
$\exp(tZ)$ for $t\ge0$ and some nonzero Lie algebra element $Z$,
then it equals $\PU(h)$.
\end{lemma}
\begin{proof}
The adjoint orbit of $Z$ spans the Lie algebra by simplicity.
For $m=h^2-1$ vary the times in
$g_1 e^{t_1 Z}\cdots g_m e^{t_m Z}$. Right translation of the
derivative at $t_j=1$ for all $j$ gives columns
$\Ad_{g_1 e^Z\cdots g_{j-1}e^Zg_j} Z$.
Choose the $g_j$ successively from the semigroup. Each prefix ranges
over a dense set, so the next column can be made independent of
those already chosen. The inverse function theorem gives an open
subset $O$ of words at strictly positive times. For every target $g$
there is a word in $gO^{-1}$ by density. Multiplication by a word
in $O$ gives $g$.
\end{proof}

\begin{lemma}[Local rotations and their extensions]\label{lem:rotate}
Under the isolated and replacement hypotheses of
Theorem~\ref{thm:replace}, the returned settings implement all
unitary conjugations on the isolated wire by
finite words at nonnegative times. With the stated triple continuity,
each such unitary channel has an implementation whose extension to
the pair is invertible as a linear map. Every pair state with either
marginal pure is then an independent product.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:form} and $J_s\omega=s/r$ give
\[
 D_y x=r(\id\otimes\langle y,\cdot\rangle)A_0(x\otimes\omega)
       =r\sum_j\gamma_j\langle y,b_j\rangle D_{b_j}x .
\]
The second equality uses the derivative of \eqref{eq:return}.
The exchanged formula holds for $E_x$. Thus the returned generators
alone are jointly irreducible on $W$. Their one-parameter groups are
unitary conjugations by the connected matrix cone action. Positive
words have compact group closure by recurrence. Its Lie algebra,
viewed as traceless Hermitian matrices via $H\mapsto\mathcal D_H$,
is nonzero and invariant under the returned motions. Hence it is all
of $W$ and the closure is $\PU(r)$. Lemma~\ref{lem:positive} gives
actual words. This is the positive-time control step
\cite{uniform,harrow}.

For each returned gate of duration $t$, divide the duration into $N$
equal parts with fresh settings. The isolated action is unchanged.
On a pair with an untouched spectator each part tends to the identity
as $N\to\infty$ by triple continuity, hence is linearly invertible
for all sufficiently large $N$. Use such subdivisions in the finite
word. The extension $U$ preserves $P$ and intertwines product
readout with the isolated rotation, by conditioning on the spectator
first. In particular $U(P)=P$. Its linear inverse need not be a
positive operation. The subdivided implementation can differ on
$K$ from an implementation without subdivisions.

Given a pure second marginal, rotate it to one of the calibrated
$b_j$ with this implementation. The rotated joint state belongs to
$P$ by Lemma~\ref{lem:replace}. Invertibility implies that the
original state belongs to $P$ as well. Its visible coordinates are
the product of its marginals, since conditioning on a first-port
outcome can only refine the pure marginal proportionally. Exchange
the ports to finish.
\end{proof}

\section{Why one spectator fixes the pair dimension}\label{sec:pair}

For pure $p$ and calibrated $b_j$, Lemma~\ref{lem:replace}
makes the set of states with those two marginals a singleton.
Its member is pure, since every decomposition must preserve both
extreme marginals term by term. This is the special case of the
centering criterion in \cite[Corollary~13]{curvature} relevant
here. We give a direct argument that avoids classifying the
representation of local operations on the full pair.

A joint state with both marginals mixed might still carry
undetected information. We eliminate this possibility using
conditional operations on one member of the pair. For selected outcomes or
sequences of outcomes their leading isolated actions have
one-dimensional output support. With a spectator the corresponding
leading maps span a linearly invertible map. Only the latter
span statement concerns all coordinates at once.

\begin{lemma}[Conditional operations with a spectator]\label{lem:probe}
Under the assumptions of Theorem~\ref{thm:replace} through
triple continuity, $P=V_2$.
\end{lemma}
\begin{proof}
\emph{Products of short pulses.}
Use the orientation in Lemma~\ref{lem:equality} in which $A_0$ is
a Hamiltonian commutator. If a transpose is required, apply it to
the coordinates of the probe wire, including its preparations and
outcome rows. There is no transposition of a hidden coordinate.
The first wire is called the data wire. The probe is fresh. A
second data wire will remain untouched.

Conjugate the isolated contact by pairs of local unitaries, using
actual implementations from Lemma~\ref{lem:rotate} for both the
initial and final rotations. Denote the resulting pulse by
$W_j(t)=U'_j T_t U_j$. Here $U'_j$ undoes $U_j$ on each isolated
site. We allow $U'_j U_j$ to act nontrivially on $K$. On products
it is the identity and under $\pi$ it induces the identity.
The Hamiltonian of the compressed derivative is the corresponding
local conjugate of the contact Hamiltonian.

For a finite list of these pulses and real $\mathbf c=(c_j)$ put
\[
 W_{\mathbf c}(t)=W_m(c_m t)\cdots W_1(c_1 t),\qquad
 R_{\mathbf c}(t)=\pi W_{\mathbf c}(t)i .
\]
For this calculation only, negative times on the \emph{isolated}
data--probe pair denote the inverse base automorphisms. These
analytic paths start in product coordinates at $I$ and are positive
on product inputs against product tests for both signs of $t$.
At zero each factor fixes independent products and acts trivially
under product readout, so the first derivative is the sum of the
rotated commutators with coefficients $c_j$. The quantity
\[
       -\Tr\big(R_{\mathbf c}''(0)-R_{\mathbf c}'(0)^2\big)
\]
is consequently a nonnegative quadratic form in $\mathbf c$ by
Lemma~\ref{lem:equality} in its path formulation. With just one
nonzero coefficient the rotations outside that pulse disappear
under $i,\pi$, and the form vanishes by $\ell''(0)=0$ and conjugacy.
A nonnegative quadratic form vanishing on every coordinate axis
is identically zero. Thus \eqref{eq:orthagree} holds for the word
with the comparison flow generated by the summed Hamiltonian $H_*$.

The interaction part of the original Hamiltonian is nonzero. Its
orbit under the two local unitary groups spans the real tensor
product of the traceless Hermitian spaces. Indeed their complexified
representations are irreducible adjoint representations of simple
Lie algebras, and the two groups vary independently. The orbit
has mean zero. Its convex hull contains zero in its interior in
that space, since a supporting functional of one sign with zero
average would vanish on the orbit. Thus any desired interaction
part of $H_*$ is obtained with a finite list and $c_j\ge0$.
We allow the accompanying local terms. From now on all pulses
are forward in time.

\emph{The second-order probe.}
Fix such a word, now with the other data wire as spectator. Use
the chosen finite circuits for the local rotations. They are fixed
maps on the triple, and the variable pulses are analytic from the
right by triple continuity. At $t=0$, on any two data wires with
an independent probe, the word acts by a fixed invertible linear
map $B$ on the data pair and the identity on the probe. Indeed
the variable contacts are then identities on the triple. By
interchange the remaining fixed circuits group into rotations on
the data pair, each invertible by construction, and rotations
cancelling on the isolated probe. The same
$B$ works for all probe inputs and effects.

Take a nonzero probe vector $v$ and rows $j,m$ with $j\ne0$,
$jv=0$, $mv=1$.
Prepare $vv^*$ and contract the output with $l_t^*l_t$, where
$l_t=j+ta m$ and $a\in\C$. Unnormalized preparations and effects
are used only in positive linear calculations. Such contractions
are positive by Lemma~\ref{lem:localgeometry}, also on a triple
by first testing the remaining pair. On the isolated data wire the
comparison amplitude is
\[
 (I\otimes l_t)e^{-\ii tH_*}(I\otimes v)
             =tM+O(t^2),\qquad M=aI-\ii(I\otimes j)H_*(I\otimes v).
\]
Every product of a pure data input and pure data test has zero
initial joint probability because $jv=0$. Apply \eqref{eq:orthagree}
with $vv^*/\|v\|^2$ and $l_t^*l_t/\|l_t\|^2$, then restore the two
normalizations. By spanning, the isolated data map is $t^2\mathcal C_M+O(t^3)$,
where $\mathcal C_M(X)=MXM^*$.

Let the full conditional map on the two data wires be $K_t$.
For any positive input $x$ with first marginal $x_1$, discarding
the untouched wire first yields
$u_{AA}K_t(x)=u[(t^2\mathcal C_M+O(t^3))x_1]=O(t^2)$.
Compactness of the base gives the same bound in norm. By spanning
and analyticity $K_t=t^2 G+O(t^3)$ with $G$ positive by closedness
of the cone,
and by the product and conditioning identities
\begin{equation}\label{eq:probe}
           Gi=i(\mathcal C_M\otimes\id),\qquad
           \pi G=(\mathcal C_M\otimes\id)\pi .
\end{equation}
When $M$ has rank one, every nonzero output on a positive input
has a pure first marginal after normalization. Lemma~\ref{lem:rotate}
puts the entire image of $G$ in $P$. The same argument applies
to a composition of such coefficient maps if the product of their
isolated matrices has rank one.

\emph{Dependence on the probe.}
For any fixed real data input $x$ and data row $b$, contract the
triple output with $b$ first. The resulting Hermitian probe matrix
has expansion
\[
 b(Bx)vv^*+tU_1(vv^*)+t^2 U_2(vv^*)+O(t^3)
\]
with $U_i$ real linear. Hence
\begin{equation}\label{eq:polynomial}
 bGx=jU_2(vv^*)j^*+
  2\operatorname{Re}\!\left(\bar a\, jU_1(vv^*)m^*\right)+|a|^2 b(Bx).
\end{equation}
For every $j'$ killing $v$, the preceding mass argument with
$a=0$ gives $j'U_1(vv^*)j'^*=0$. Polarizing on $v^\perp$ gives
$jU_1(vv^*)=\gamma v^*$. The middle term thus uses only $\gamma$.

\emph{Matrix order $r\ge3$.}
In a basis numbered from zero let
$S_0=\sum_{k=0}^{r-2}e_{k+1}e_k^*$ and $S_1=e_0e_{r-1}^*$.
Choose the interaction part $D+D^*$ with
\[
 D=\ii S_0\otimes e_0e_1^*+\ii S_1\otimes e_0e_2^*,
 \qquad v=e_1+z e_2,\qquad j=e_0^*,\quad m=e_1^* .
\]
The data local term drops out and the probe local term adds an
affine scalar $h(z)$. Set $a=\alpha-h(z)$ to get
$M=\alpha I+N(z)$ with $N(z)=S_0+z S_1$.
The entries $\gamma,\bar z\gamma$ of $jU_1(vv^*)$ have bidegree
at most $(1,1)$ in $z,\bar z$. Hence $\gamma$ is holomorphic
affine. By \eqref{eq:polynomial} the full map $G_{z,\alpha}$
is Hermitian quadratic in $(1,z,\alpha)$ with $|\alpha|^2$
coefficient $B$.

Take $z=\lambda^r$, $\lambda\ne0$, and compose $r-1$ coefficient
maps with $\alpha=-\xi^k\lambda$, $k=1,\ldots,r-1$ and
$\xi=e^{2\pi\ii/r}$. Since $N(z)^r=zI$ and $e_0$ is cyclic,
the eigenvalues are the $r$ distinct roots of $z$. The product
of the isolated matrices has rank one. Hence the image of every
composed map lies in $P$. Its coefficient of
$\lambda^{r-1}\bar\lambda^{r-1}$ is $B^{r-1}$, since each step
contributes only degrees $0,1,r$ in either variable. Passing to
the quotient by $P$ and comparing coefficients shows
$\im B^{r-1}\subseteq P$. This proves the claim by invertibility.

\emph{Matrix order two.}
With Pauli matrices $X,Z$, choose the interaction part
$X\otimes X+\delta Z\otimes Z$, $0<\delta<1$. Take
$v=(1,z)^{\mathsf T}$, $j=(-z,1)$ and $m=(1,0)$. Absorb the
local scalar polynomial of degree at most two into $\alpha$ as
before. Now
\[
 M=\alpha I-\ii(1-z^2)X+2\ii\delta zZ .
\]
The entries $\gamma,\bar z\gamma$ have bidegree at most $(2,1)$,
so $\gamma$ is holomorphic of degree at most two. The first term
of \eqref{eq:polynomial} has bidegree at most $(2,2)$. Thus the
coefficient map is Hermitian quadratic in $(1,z,z^2,\alpha)$
with $|\alpha|^2$ coefficient $B$. On an open disk choose a
holomorphic square root
$\alpha(z)^2=-(1-z^2)^2-4\delta^2z^2$ away from the zeros.
The matrix has zero determinant and is nonzero. The radicand has
four simple zeros, as seen from $1-z^2\pm2\ii\delta z$, so its
square root is not rational. The four holomorphic functions are
linearly independent. Their Taylor coefficient vectors at any
point of the disk therefore span $\C^4$. A Hermitian quadratic
form vanishing on their joint values vanishes between every two
Taylor coefficient vectors by comparison of mixed coefficients.
Since each map has image in $P$, apply this observation with
$b$ annihilating $P$ in \eqref{eq:polynomial}. It gives $bBx=0$
for every $x$. Again $\im B\subseteq P$ and $P=V_2$.
\end{proof}

\section{Composition and exact instruments}\label{sec:actual}

\subsection{From the pair to all types}

\begin{proof}[Proof of the composition claims of Theorem~\ref{thm:replace}]
Lemma~\ref{lem:probe} gives the pair dimension. We first extend
local tomography to all widths. In the preparation alternative,
a contact on two independent inputs produces a linear combination
of products. Tensoring with independent preparations on untouched
wires preserves that statement. Every allowed preparation circuit
therefore stays in the product span. At each of the unbounded
widths where the circuits span, products span too. Padding with
fixed states and discarding them gives the same conclusion at
every smaller width.

In the readout alternative, follow one outcome history backwards.
A product row pulled back by a contact is a linear combination of
product rows on its two wires. This remains true with product rows
on all other wires, since those outcomes can be conditioned on first.
Local operations pull rows back to local rows. A discard inserts
the unit, a source contracts a row to a scalar, and permutations
reorder the factors. Sum over histories. Separation makes the product
row span the full dual. In either alternative the products of local
bases and their dual rows now pair as tensor bases at every width.

For arbitrary types $X,Y$ append their respective complements in
fixed states and identify each enlarged type reversibly with a
power. Both embeddings have a physical left inverse by discarding.
Product rows on the two powers pull back to product rows on $XY$,
so these separate states as well. In these coordinates the action
of a local event with arbitrary spectators is determined on products
and thus equals its isolated action tensored with the identity.

\emph{Fixing the orientation.}
We spell out the consistency argument, cf.\ \cite[Sec.~4]{orbit}.
Now $R(t)=e^{tA_0}$ since $i\pi=I$ on $V_2$. By
Lemma~\ref{lem:equality} either $A_0$ is a Hamiltonian commutator or
we may obtain one by transposing the second site. In the latter case
temporarily transpose every even site of a chain. Adjacent contacts
then act by unitary conjugations. Indeed transposing the first site
instead differs by a full pair transpose, which takes a Hamiltonian
commutator to another one. All local conjugations are still actual
by Lemma~\ref{lem:rotate}.

For two blocks with all local conjugations available, an edge
coupling with a nonzero interaction component gives the full joint
unitary group modulo phase. To see this, take the compact group
closure of positive words, using recurrence. Its Lie algebra
contains the interaction after subtracting local terms. As in
Lemma~\ref{lem:probe}, local conjugation spans the tensor product
of the two traceless Hermitian spaces. Along with local terms these
give every traceless Hamiltonian. Lemma~\ref{lem:positive} gives
exact implementation because a nonconstant arc is available.
Adjoin one site at a time. The last edge has a nonzero interaction
across each new cut, so the argument applies at every width.

The cone contains all products of rank-one projectors. Unitary
invariance and convexity give all positive semidefinite matrices.
Conversely products of rank-one rows are nonnegative on the cone
by Lemma~\ref{lem:localgeometry}, taking limits at fixed width.
Unitary invariance gives every rank-one test. This proves the reverse
inclusion. The temporary alternating convention is impossible already
on three wires. Physical interchange of sites one and two would act
as matrix interchange followed by transposition on both those sites.
Apply it to a maximally entangled projector on one and three times
a pure state on two. The result contains the partial transpose of
that projector on two and three. This equals Hilbert-space swap
divided by $r$, with a negative eigenvalue on the antisymmetric
subspace. This contradicts positivity of interchange.

\emph{Factors and channels.}
Every event between powers is completely positive. Its action on
one half of an unnormalized maximally entangled projector gives a
positive Choi matrix. Decomposing the matrix into outer products
and reshaping their vectors gives a Kraus representation.

For each type $X$, let $j_X$ append a pure complement and identify
the whole with a power, and let $r_X$ undo the identification and
discard the complement. Then $r_Xj_X=I$. The image of the base is
the face with the specified pure marginal. In fact every conditioning
on the other factor refines this marginal proportionally, and product
rows separate. Such a face consists of all density matrices supported
on a subspace. A relative interior point has support containing those
of all other members, and dominates a positive multiple of every
state on its support. Use that support as the Hilbert space of $X$.

The image of $j_X\otimes j_Y$ is precisely the matrix base on the
tensor product of the supports. Its linear span is the Hermitian
space there by product spanning. The channel
$(j_Xr_X)\otimes(j_Yr_Y)$ fixes the span pointwise, so every density
matrix there is recovered by $r_X\otimes r_Y$. Comparing this
embedding with $j_{XY}$ gives mutually inverse completely positive
channels between the supports, obtained by decoding and re-encoding
between powers. They are unitary changes of basis. Indeed the
dimensions agree and for Kraus families $(A_i),(B_j)$ each $B_jA_i$
is scalar by the rank-one Choi matrix of the identity. Some product
is nonzero, hence all $A_i$ are proportional. Trace preservation
proves the assertion. This gives compatible matrix coordinates.
Encoding the output and decoding the input of any event now proves
its complete positivity. In particular the decoder on a whole
power has matrix expression $R\mapsto \iota_X^*(j_Xr_X)(R)\iota_X$ where
$\iota_X$ denotes the inclusion isometry of the chosen support.

\emph{Exact probabilities.}
It suffices to implement instruments between powers. Extend one
between supports by decoding its input and encoding its output,
then put the physical encoder and decoder around the implementation.
Two distinct sharp outcomes already give a readable bit. The
corresponding binary effect has eigenvalues zero and one, so products
of two orthogonal pure eigenstates give arbitrarily many readable
flags $f_{ia}$, indexed by recorded outcome $i$ and Kraus index $a$.
For the joint readout effects $F_b$ and flag vectors $f_c$,
$0\le F_b\le I$ and perfect discrimination imply
$F_b f_c=\delta_{bc}f_c$. Thus all cross terms between distinct
labels vanish, including those with equal recorded outcome.
For target Kraus maps $K_{ia}$ the map
\[
       \psi\longmapsto\sum_{i,a}K_{ia}\psi\otimes f_{ia}
\]
is an isometry by normalization. Append fixed pure blanks to reach
the same width on both sides. Extend the isometry on the input
subspace to a unitary, read the flags, forget $a$ and discard extra
wires. This realizes every branch at the prescribed probability
in a single test. Finally a state with spectral weights $p_j$
has an actual purification on a copy, the projector on
$\sum_j\sqrt{p_j}\,|j\rangle\otimes|j\rangle$ in its eigenbasis.
\end{proof}

\subsection{What the measurements force in matrix coordinates}

We can now read off the restriction on the contact itself.
The effect for outcome $i$ has eigenvalue one on the ray $a_i$
and zero on each $a_k$ for $k\ne i$, by perfect discrimination.
Thus the rays are orthogonal. Their positive mixture is $I/r$,
so they form a basis with uniform weights, and the effects are the
corresponding rank-one projectors. The same holds for the $b_j$.
Using the two identities \eqref{eq:return} on $a_i\otimes b_j$
shows that every grid projector is fixed. Consequently the contact
Hamiltonian is diagonal in this product basis,
\begin{equation}\label{eq:gridform}
            H=\sum_{ij} c_{ij}\,a_i\otimes b_j,\qquad c_{ij}\in\R .
\end{equation}
The coefficients are defined up to a common additive constant.
They need not equal the boundary energy sums. In particular the
evolution conserves each local boundary energy separately on
arbitrary states.

Conversely, in ordinary complex quantum theory \eqref{eq:gridform}
fixes the grid, and the marginal generators are commutators with
linear combinations of the column matrices $\sum_i c_{ij}a_i$
and the row matrices $\sum_j c_{ij}b_j$, respectively. Dependence
on settings is equivalent to some nonzero mixed difference
$c_{ij}-c_{i'j}-c_{ij'}+c_{i'j'}$, since vanishing of all such
differences means $c_{ij}=s_i+t_j$. For a setting-dependent
contact the joint irreducibility test is equivalent to generation
of $\mathfrak{su}(r)$ by the traceless parts of these matrices
multiplied by $-\ii$. Indeed the generated algebra is itself a
nonzero invariant subspace under their adjoint actions, and
$\mathfrak{su}(r)$ is simple. This characterizes the quantum
contacts passing the grid and slope tests for the specified bases.
The routing experiment remains a separate physical requirement.

\subsection{Realizing both calibrations in quantum theory}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:replace}]
In matrix order $r\ge2$ use
\begin{equation}\label{eq:model}
 P_0=\operatorname{diag}(r^2 j+j^2)_{j=0}^{r-1}-cI,\qquad
 (Q_0)_{jk}=1-\delta_{jk},\qquad H=P_0\otimes Q_0 ,
\end{equation}
where $c$ makes $P_0$ traceless. Choose an orthonormal eigenbasis
of each local matrix for the corresponding sharp measurement, even
at degeneracies. Both ensembles have uniform average $I/r$. Assign
energy values $\varepsilon_i=ri$, $\varphi_j=j$ with indices from
zero. All sums are distinct. Both local energies commute separately
with $H$, so the grid is fixed. On a sharp setting the other
wire undergoes the rotation generated by its local matrix times
the eigenvalue of the setting.

The slope families contain nonzero multiples of both commutators.
The ordered nonzero gaps of $P_0$ are distinct. For a positive gap,
the quotient and remainder on division by $r^2$ give $j-k$ and
$j^2-k^2$, hence the pair. In the complexified Lie algebra,
interpolation in the adjoint action of $P_0$ on $Q_0$ therefore
isolates every off-diagonal matrix unit. Brackets give the diagonal
differences \cite{altafini}. Simplicity gives real irreducibility on
the traceless Hermitians. The slopes vary, and products span and
separate at every width.

Use one more $r$-level wire as a flag. In a two-level subspace prepare
$|\eta\rangle=(|0\rangle+|1\rangle)/\sqrt2$. Control identity and
interchange in that basis. Reading it gives both routes with equal
weights on every extension. For identical pure inputs the total
vector is unchanged, so the flag energy $I-|\eta\rangle\langle\eta|$
returns to zero. This completes the construction. The routing experiment by
itself also works with real amplitudes.
\end{proof}

\paragraph{A routing pulse with a conserved excitation.}
There is also a realization using two equal-gap cells in their
one-excitation sector. Start in $|01\rangle$, let $V_c$ exchange
the cells and let $\Pi_\pm=(I\pm\mathsf S)/2$ on the carriers.
Use the unitary
\[
 U=\Pi_+\otimes I+\Pi_-\otimes V_c
   =\exp[-\ii\pi\,\Pi_-\otimes(I-V_c)/2] .
\]
For identical carrier Hamiltonians during routing the generator
commutes with total bare energy and separately with the cell
excitation number. Reading the sum and difference basis of
$|01\rangle,|10\rangle$ gives branch matrices $I/\sqrt2$ and
$\mathsf S/\sqrt2$. Within the occupied sector the first cell
energy has the unique zero $|01\rangle$. It can be extended by
a positive penalty outside the sector for the calibration.
Matched pure carriers have no antisymmetric component, so the cells
return exactly. For other inputs a first-cell excitation is paid
for by the second cell. This statement concerns the routing pulse.
Moving a carrier between different local fields and switching the
interaction can have separate energy costs.

\section{Limits of the energy tests}\label{sec:limits}

\subsection{A common charge forces a positive cost}\label{sec:charge}

Suppose a nonconstant affine charge $h$ is used on both carriers,
extended linearly from the base to $V$. The obstruction below
requires conservation only to first order on product inputs.
Tajima, Takagi and Kuramochi \cite{ttk} relate quantum recovery errors
to symmetry and the coherence of an auxiliary system. Here we bound
marginal volume losses by the local charge response. Neither a quantum
representation of the pair nor a charge on its hidden subspace is
assumed.

\begin{theorem}[An obstruction for a common bare charge]\label{thm:obstruct}
Under the isolated assumptions, suppose $\alpha,\gamma$ are nonzero
real constants and
\begin{equation}\label{eq:common}
         \alpha h(D_yx)+\gamma h(E_xy)=0
            \qquad (x,y\in\Omega_A).
\end{equation}
Let $H=\max_{\Omega_A}h-\min_{\Omega_A}h$, $h_0=h|_W$ and
\[
 C_1=\max_{y\in\Omega_A}\|hD_y|_W\|,\qquad
 C_2=\max_{x\in\Omega_A}\|hE_x|_W\|
\]
in the dual norm induced by the Jordan trace inner product.
Then $C_1,C_2>0$. Uniformly over all finite setting ensembles
of mean $\omega$,
\begin{equation}\label{eq:chargefloor}
 \bar q_1\ge
 \frac{C_1^2}{\big(|\gamma/\alpha|H/\sqrt d+\sqrt{r-1}\,\|h_0\|\big)^2},
 \qquad
 \bar q_2\ge
 \frac{C_2^2}{\big(|\alpha/\gamma|H/\sqrt d+\sqrt{r-1}\,\|h_0\|\big)^2}.
\end{equation}
On either port each such ensemble includes a setting for which
repetition at any sufficiently short fixed positive duration
drives some nonzero state difference to zero.
\end{theorem}
\begin{proof}
If $C_1=0$, then $hD_y=0$ since $D_y\omega=0$.
Equation~\eqref{eq:common} gives $hE_x=0$ by spanning.
The kernel of $h_0$ is a common nonzero proper invariant subspace
as $\dim W>1$, a contradiction. Exchange the ports for $C_2$.

\emph{A conditional estimate.}
Fix a normalized setting $b$ and any mathematical effect $0\le f\le u$.
Consider
\[
 U_s=e^{-sD_b}P_b(s),\qquad
 V_s=e^{-sD_b}(\id\otimes f)R(s)(\,\cdot\,\otimes b),\qquad m=f(b).
\]
Both $V_s$ and $U_s-V_s$ are positive for both time signs
by Lemma~\ref{lem:localgeometry} and the isolated inverse.
They start at $mI,(1-m)I$ with opposite derivatives since $U'_0=0$.
By \eqref{eq:form} write
\[
 V'_0=K_{f,b}+J_v,\qquad K_{f,b}\in\mathfrak k,\qquad
 \langle v,x\rangle=f(E_xb).
\]
The last identity follows by applying $u$. For $0<m<1$
apply \eqref{eq:costpeirce} to both paths on a primitive $p$ and add.
The two squared tangents agree. The inverse weights from the
two initial masses add to $1/[m(1-m)]$. Averaging, using \eqref{eq:design}
and $\Tr U''_0=-q_b$, gives
\[
 \frac{q_b}{T}\ge
 \frac{\E_p\|K_{f,b}p+\Pi_p v/2\|^2}{m(1-m)}
 =\frac{\|K_{f,b}\|_F^2+(\beta/2)\|v_W\|^2}{T m(1-m)}
\]
where $v_W$ is the orthogonal projection onto $W$.
The mixed term averages to zero since $K_{f,b}\omega=0$.
For $m=0$ or $1$ one of the two positive paths starts at the
zero map and has vanishing derivative by pointedness, as both a
derivative on a positive input and its negative lie in the cone. Thus in every case
\begin{equation}\label{eq:condcharge}
 \|K_{f,b}\|_F^2+(\beta/2)\|v_W\|^2\le m(1-m)q_b .
\end{equation}

\emph{Two choices of the effect.}
Use $f=(h-(\min_{\Omega_A}h)u)/H$.
Equation~\eqref{eq:common}, extended by linearity in the first
argument, gives $\langle v,x\rangle=-\alpha h(D_bx)/(\gamma H)$.
Since $m(1-m)\le1/4$,
\[
       \|hD_b|_W\|\le|\gamma/\alpha|\,H\sqrt{q_b/(2\beta)} .
\]
Next fix normalized $y$ and use $f_y=\langle y,\cdot\rangle$,
which is an effect in the dual order since $0\le y\le e$.
Write $m_b=f_y(b)$. By $\E_b b=\omega$ and \eqref{eq:form},
\[
 \frac{D_y}{r}=(\id\otimes f_y)A_0(\,\cdot\,\otimes\omega)
       =\E_b\big[m_b D_b+K_{f_y,b}\big].
\]
Indeed the mean $J_v$ vanishes because $E_x\omega=0$ for all $x$.
Apply $h$ and restrict to $W$. The range of a derivation is in $W$.
By Cauchy--Schwarz and \eqref{eq:condcharge},
\[
 \frac{\|hD_y|_W\|}{r}
 \le\sqrt{\bar q_1}\left(
 \frac{|\gamma/\alpha|H}{\sqrt{2\beta}}\sqrt{\E_b m_b^2}
       +\|h_0\|\sqrt{\E_b m_b(1-m_b)}\right).
\]
Now $\E_b m_b=1/r$, so the two expectations under the square
roots are at most $1/r$ and $(r-1)/r^2$ respectively.
Use $2\beta=dr$, maximize over $y$, and exchange roles to obtain
\eqref{eq:chargefloor}.

Some setting has $q_b>0$. At all sufficiently small $s>0$,
$|\det P_b(s)|\le e^{-q_b s^2/4}$. As the mass row is fixed,
the restriction to $W$ has an eigenvalue of modulus at most
$e^{-q_b s^2/(4(n-1))}$. Its real stable subspace contains a
nonzero difference of states, by interiority of $\omega$.
The decaying difference may depend on $s$. The other orientation
is identical.
\end{proof}

For the usual common charge take $\alpha=\gamma=1$.
Equations~\eqref{eq:chargefloor} and \eqref{eq:factor} then give
a strictly positive lower limit for $\mathcal W(s)/s^2$ even when
$\ell''(0)=0$. This concerns the two bare charges and is consistent
with overall conservation in a larger machine exchanging energy
with the pair.

\subsection{Two ways information can leave a retained particle}\label{sec:counter}

\begin{proposition}[Resonant transfer with an exact reset]\label{prop:real}
A nondegenerate common one-particle energy, exact conservation of its additive distribution, microscopic reversibility and repeated physical resetting of the active device are compatible with decay of every signal difference for every fixed setting and duration $0<s<\pi/2$. They permit $\ell''(0)=-2$.
\end{proposition}
\begin{proof}
Use real two-level systems with energy $|1\rangle\langle1|$. Let $X,Z$ be the usual real Pauli matrices,
$J=XZ=|1\rangle\langle0|-|0\rangle\langle1|$. Put
\[
 R=|10\rangle\langle01|-|01\rangle\langle10|
       =(J\otimes X-X\otimes J)/2,\qquad U_s=\exp(sR).
\]
The nontrivial rotation stays in the one-excitation space. The slopes are $D_p=\Tr(Xp)[J,\cdot]/2$ and $E_p=-D_p$. They have the required nonconstant response and act irreducibly on the traceless symmetric plane. In orthonormal coordinates the pair motion on real symmetric matrices is special orthogonal, and the hidden complement of the product space is the line of $J\otimes J$. The determinant of the visible block is the complementary cofactor
\[
        \tfrac14\langle J\otimes J,U_s(J\otimes J)U_s^{\mathsf T}\rangle
        =(1+\cos(2s))/2=\cos^2 s .
\]
Indeed the $00,11$ block contributes two to the numerator and the single-excitation block contributes $2\cos(2s)$.

With $c=\cos s$, $v=\sin s$ and $x_p=\Tr(Xp)$, the action on differences in $(X,Z)$ coordinates is
\[
         \begin{pmatrix} c&v x_p\\-cv x_p&c^2\end{pmatrix}.
\]
Exchange of roles replaces $s$ by $-s$. For $0<s<\pi/2$ the trace is $c+c^2$ and the determinant is in $[c^3,c]$. The characteristic polynomial at $1$ is at least $(1-c)(1-c^2)>0$ and at $-1$ is positive. Both eigenvalues are strictly inside the unit disk, by the product for a conjugate pair and the two endpoint tests for real roots.

Swapping with a fresh copy resets the pointer for any prescribed setting. For
energy eigenstates even the same interaction suffices. A pulse at $3\pi/2$ on a spent pointer and a fresh ground cell sends $|a,0\rangle$ to $|0,a\rangle$ for $a=0,1$. With an excited cell use $\pi/2$ to send $|a,1\rangle$ to $|1,a\rangle$. These transfers preserve entanglement with every reference. The active pointer is exactly fresh. For ground settings the two contrasts decay as $c^m$ and $c^{2m}$. The two inputs $(I\pm\eta X)/2$ for $0<\eta\le1$ give identical energy histories with ground
settings, since a joint sign flip of the $X$ coordinates by local
$Z$ matrices commutes with the pulses and the energy readings. All spent cells must be counted. For a finite run without intermediate destructive readout,
inverting all pulses on the cells and the signal restores the
joint input. The comparison of energy histories concerns separate
runs with measurements. No irreversible measurement is undone. In the forward experiment that growing archive is inaccessible. The common energy cannot tell $01$ from $10$.
\end{proof}

\paragraph{Equality at finite duration.}
In Proposition~\ref{prop:real}, choose the two $X$ eigenstates
with equal weights as settings at each port, and use the four
$X,Z$ eigenstates with equal weights as signal probes. They
have the real moments \eqref{eq:design}. For $x_p=\pm1$ the displayed
difference matrix is $\operatorname{diag}(1,c)$ times a rotation
in the $(X,Z)$ plane. Its inverse rotation is a real quantum
channel. Use it as the independent return. The returned matrix
has trace $1+c$ on $W$ and the forward determinant is $c>0$
for $0<s<\pi/2$, in both orientations. Since $T=4$,
$\mathcal E(s)=g(1-c)/4$ attains the endpoint version of
\eqref{eq:finite} throughout this interval.

\begin{proposition}[Detuning alone leaves a record in correlations]\label{prop:sign}
Even with distinct energy sums, with exact conservation of each port energy and with every energy grid state fixed, relaxation and strictly negative curvature are possible if the replacement experiment is omitted.
\end{proposition}
\begin{proof}
Use a classical variant of the composition in \cite{latent}.
Each wire has a qubit. Each unordered pair of wires has a hidden
classical sign. A state is a list of positive matrices on the
qubits, indexed by all sign assignments, with total trace one.
Joining independent blocks inserts independent fair signs across
the cut. Local product readout sums out those signs.

Allow arbitrary block preparations and destructive block tests,
local unitary rotations, permutations and the contacts below,
together with finite circuit operations. A block test acts on its
wires and internal signs and deletes incident crossing signs.
The contact on a pair uses only its own sign. Disjoint operations
commute, since a crossing sign is untouched while both endpoints
survive, discarded on deletion of either endpoint and initialized
afresh on creation. Permutations transport the signs with their
endpoints. Each new sign is inserted once, giving associativity.
These prescriptions also determine extensions of histories by the
partial injection of surviving input wires into the output, with
only finitely many injections at fixed widths. Thus allowing
arbitrary untouched references is consistent with finite-dimensional
event spaces. Joint tests separate the full lists.

Conditional on the fresh fair sign $\sigma$ across a pair, evolve by the Hamiltonian
\[
          H_\sigma=(1+\kappa\sigma) Z\otimes X,
                   \qquad 0<\kappa<1 .
\]
Use the two boundary energies $(I-Z)/2$ and $I-X$, with gaps $1$ and $2$. Both commute with every $H_\sigma$. The mean slopes are those of $Z\otimes X$ and give rotations about two independent axes. All grid states including their original sign distributions are fixed. Tracing the sign yields $A_0=\mathcal D_{Z\otimes X}$ and $F=(1+\kappa^2)A_0^2$, hence
\[
          \ell''(0)=\kappa^2\Tr A_0^2=-32\kappa^2 .
\]
Here $\mathcal D_H=-i[H,\cdot]$. There are eight real rotating directions of angular speed two. For an $X$ eigenstate on the second port the first coherence is multiplied by $e^{\mp 2is}\cos(2\kappa s)$. Each new independent carrier supplies a new sign. After $m$ collisions the modulus factor is $|\cos(2\kappa s)|^m$. The same happens with the roles exchanged. For these sharp inputs the setting marginals stay pure. Even the marginal of the bank of devices is unchanged for a fixed sharp stream. The signal and the crossing records together contain the missing information.

For a sharp second setting and a first input with coherence,
conditioning on the sign gives two distinct first outputs at
generic short times. An independent product would have the same
output in both sign blocks. Hence Lemma~\ref{lem:replace} rules out
the calibrated replacement. A random permutation with a retained
copy of its classical decision does not meet the calibration.
\end{proof}

\subsection{Zero quadratic cost with repeated loss}\label{sec:quartic}

\begin{proposition}[Fourth-order cost and decay]\label{prop:quartic}
A complex quantum interaction can have $\mathcal E(s)=O(s^4)$
and $\ell''(0)=0$ while repetition loses some contrasts at every
sufficiently short fixed positive duration. This also gives
$\mathcal W(s)=O(s^4)$ under the exact gap and \eqref{eq:budget}.
\end{proposition}
\begin{proof}
Use the Hamiltonian $Z\otimes X+\lambda I\otimes Z$ with real $\lambda\ne0$ and the two Pauli spectral settings of $Z$ and $X$ with uniform weights. The first marginal slopes are commutators generated by
$\Tr(Xy)Z$ and the second by $\Tr(Zx)X+\lambda Z$.
Their span includes rotations about two independent axes. Conditional on the first $Z$ eigenvalue the second wire undergoes $U_\pm=\exp[-is(\pm X+\lambda Z)]$. In this role the second signal can be restored exactly. With the second wire in $|{+X}\rangle$, the first signal coherence acquires the multiplier
\[
 k(s)=\langle {+X}|U_-^*U_+|{+X}\rangle
   =1-\frac{2\sin^2(\nu s)}{\nu^2}-i\,\frac{\sin(2\nu s)}{\nu},
       \qquad \nu=\sqrt{1+\lambda^2}.
\]
The other setting gives its conjugate. Thus
\[
             |k(s)|^2=1-\frac{4\lambda^2}{\nu^4}\sin^4(\nu s).
\]
The inverse interaction with a fresh copy of the same $X$ setting
has multiplier $\overline{k(s)}$ for the positive setting, so the
returned coherence has multiplier $|k(s)|^2$ in both cases. The
diagonal entries do not change. In the opposite orientation, a
fresh $Z$ setting implements the exact inverse of $U_\pm$. Neither
return uses the signal label.

For $h_p(x)=g(1-\langle p,x\rangle)$, the first orientation multiplies
two traceless directions by $|k(s)|^2$ and fixes the third after
return. By \eqref{eq:fidelity} with $T=6$ and equal port weights,
\[
 \mathcal E(s)/g=\frac{1-|k(s)|^2}{6}
              =\frac{2\lambda^2}{3\nu^4}\sin^4(\nu s).
\]
For an ideal external drive on the signal and both devices take
the interaction off at the endpoints. Under unitary evolution
the mean work supplied is $\int\Tr(\rho(\tau)\dot H(\tau))\,d\tau$
with the corresponding energy jumps at switches, since
$\Tr(\dot\rho H)=0$. Subtract the net gain of the devices to
obtain the signal gain, including all changes of boundary fields
in the accounting. This implements the mean balance for ideal
driving. No finite autonomous battery model is inferred.

In the forward direction repetition gives $|k(s)|^m\to0$ at every sufficiently small fixed $s>0$. The full pair is complex quantum, so the product coordinates
describe unitary conjugation and $\ell''(0)=0$. The example separates subquadratic expenditure from exact return
in Theorem~\ref{thm:energy}.
\end{proof}

\subsection{Sharpness for the calibrated signal energy}

The factor in \eqref{eq:energy} can be attained at the level of
the observable signal energy. The following construction also
explains the factor of two from averaging the ports.

\begin{proposition}[Attainment on a matrix wire]\label{prop:attain}
For each $r\ge2$ there is a model satisfying the isolated assumptions
with $\ell''(0)<0$ and an independent return such that, for the
endpoint functional $\mathcal E(t)=g\,\E_{P,p}(1-\langle p,QPp\rangle)$,
\[
        -\ell''(0)=\frac{4nT}{g}
                  \lim_{t\downarrow0}\frac{\mathcal E(t)}{t^2}.
\]
\end{proposition}
\begin{proof}
Use the sign model of Proposition~\ref{prop:sign}, now with
$r$-level wires and the matrices in \eqref{eq:model}. Take
\[
 H_\sigma=P_0\otimes Q_0+\sigma\kappa P_0\otimes I,\qquad \kappa>0 .
\]
The mean generator and both slope families are unchanged from
the quantum realization. With $\mathcal D=\mathcal D_{P_0}$,
averaging the squares of the generators gives
\[
 F-A_0^2=\kappa^2\mathcal D^2\otimes I,\qquad
              -\ell''(0)=n\kappa^2\|\mathcal D\|_F^2 .
\]
Use the uniform spectral settings. Undo the known mean rotation
at each port by a local unitary, without accessing the sign.
The second signal returns exactly, since the extra term acts on
its setting alone. The first signal retains the channel
\[
       B_t=\tfrac12\big(e^{\kappa t\mathcal D}
                         +e^{-\kappa t\mathcal D}\big).
\]
The real operator trace of conjugation by a unitary $U$ is
$|\Tr U|^2$, by complexifying and using matrix units in its
eigenbasis. Thus \eqref{eq:fidelity} gives
\[
 \frac{\mathcal E(t)}g
    =\frac{n-1-\Tr_W B_t}{2T}
    =\frac{r^2-|\Tr e^{-\ii\kappa tP_0}|^2}{2T}
    =\frac{\kappa^2t^2}{4T}\|\mathcal D\|_F^2+O(t^4).
\]
This proves the equality.
\end{proof}

Rescaling the nonzero traceless diagonal to $P_0=Z$ and taking
$Q_0=X$ on a qubit gives $n=4,T=6$,
$\mathcal E(t)/g=(1-\cos(2\kappa t))/6$ and
$-\ell''(0)=32\kappa^2$. In Proposition~\ref{prop:sign} both ports
lose coherence, whereas here only one does. Attainment concerns
the calibrated signal functional. Translating it into an equality
for the net energy of a particular apparatus requires the full
account \eqref{eq:budget} with the exact gap. No assertion about
the separate work needed to operate or reset a controller follows.

\paragraph{Four qubit examples.}
Use uniform spectral settings of $Z,X$. Write $H=Z\otimes X$ and
$c_t=\cos(2\kappa t)$. The middle columns give the coherence
multipliers after the indicated return, in the $Z$ and $X$ bases
respectively. The sign is inaccessible. Undo the known local
rotation in the first three rows and use the fresh inverse pulse
of Proposition~\ref{prop:quartic} in the last. For multipliers
$a,b$ the deficit is $(2-a-b)/6$ by \eqref{eq:fidelity}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Hamiltonian & First port & Second port & $-\ell''(0)$ & $\mathcal E(t)/g$\\
\midrule
$H$ & $1$ & $1$ & $0$ & $0$\\
$(1+\sigma\kappa)H$ & $c_t$ & $c_t$ & $32\kappa^2$ & $(1-c_t)/3$\\
$H+\sigma\kappa Z\otimes I$ & $c_t$ & $1$ & $32\kappa^2$ & $(1-c_t)/6$\\
$H+\lambda I\otimes Z$ & $|k(t)|^2$ & $1$ & $0$ & $(1-|k(t)|^2)/6$\\
\bottomrule
\end{tabular*}
\end{center}

\subsection{Attainment of the noncomplex threshold}\label{sec:sharpReal}

\begin{proposition}[Real matrices of every order]\label{prop:attainreal}
For each $r\ge2$ real quantum theory on the powers of $\R^r$
admits an isolated contact and mean-$\omega$ setting ensembles for
which the lower comparison in \eqref{eq:comparison} and both
thresholds \eqref{eq:threshold}, \eqref{eq:rankfree} are attained,
using the exact signal functional $\mathcal E$ for the thresholds.
\end{proposition}
\begin{proof}
Write $\operatorname{ad}_B(x)=[B,x]$. In the standard real basis
put $F_j=e_je_{j+1}^{\mathsf T}-e_{j+1}e_j^{\mathsf T}$,
$K_1=F_1$ and $K_2=\sum_{j=2}^{r-1} F_j$.
For nonzero traceless symmetric $S$, use orthogonal conjugation by
$\exp(tG)$ with
\[
 G=K_1\otimes S+I\otimes K_2,\qquad
 D_b=\Tr(Sb)\operatorname{ad}_{K_1},\qquad
 E_a=\operatorname{ad}_{K_2}.
\]
The slopes follow by partial trace. This extends the rebit
interaction of \cite[Sec.~4]{curvature} to arbitrary real order.
Starting with $F_1$, the identity
$-\operatorname{ad}_{F_j}^2(\sum_{k>j}F_k)=F_{j+1}$
for $j<r-1$ extracts the adjacent rotations successively.
They generate $\mathfrak{so}(r)$. Its action on the traceless
symmetric matrices is irreducible, since one can diagonalize
by a proper rotation, permute the diagonal using signed permutations
and rotate diagonal differences to off-diagonal units. Here and below
the off-diagonal units in the symmetric space are symmetrized.
This includes $r=2$, for which $K_2=0$.

For the second-port settings take a uniform eigenbasis of $S$,
and for the first take any finite ensemble of mean $I/r$.
The marginal second derivatives, by tracing the double commutator,
are
\begin{align*}
 P_b''(0)&=\Tr(S^2b)\operatorname{ad}_{K_1}^2+
                   \Tr([S,K_2]b)\operatorname{ad}_{K_1},\\
 \widetilde P_a''(0)&=\operatorname{ad}_{K_2}^2+
                         \Tr(K_1^2a)\operatorname{ad}_S^2 .
\end{align*}
In the second line the mixed terms vanish as $\Tr(K_1 a)=0$.
In an eigenbasis of $S$ the real operator trace of
$\operatorname{ad}_S^2$ on symmetric matrices is
$\sum_{i<j}(s_i-s_j)^2=r\|S\|_F^2$.
Also $\|\operatorname{ad}_{K_1}\|_F^2=8+2(r-2)=(r+2)\|K_1\|_F^2$.
The traceless symmetric plane on the first two basis vectors
rotates at speed two, and its couplings to the remaining basis
vectors give $r-2$ planes of speed one. Thus for
$B=\|K_1\|_F^2\|S\|_F^2$,
\[
 \bar q_1=0,\qquad \bar q_2=B,\qquad M=(r+2)B,\qquad
 \Delta=B .
\]
Indeed in \eqref{eq:variance} all setting variances vanish.
Take a finite pure probe design as in Section~\ref{sec:account}.
Use the inverse slope rotations as actual independent returns.
By the endpoint calculation in Section~\ref{sec:account},
$\lim_{t\downarrow0}\mathcal E(t)/t^2=gB/(4T)$.
Here $\beta/T=1/(r+2)$ and $r_{\max}=r$, proving both threshold
equalities.

Finally the full symmetric pair space is the orthogonal sum of
the tensor squares of the symmetric and skew matrix spaces.
The generator $\operatorname{ad}_G$ is skew for the Frobenius
metric. Writing its block from products into the skew tensor square
as $C$, one has $F-A_0^2=-C^*C$. Direct expansion gives
\[
 C=J_{K_1}\otimes\operatorname{ad}_S,\qquad
 J_{K_1}(x)=(K_1x+xK_1)/2.
\]
On an orthonormal symmetric basis $\|J_{K_1}\|_F^2=1+2(r-2)/4$,
from the first two diagonal units and the off-diagonal pairs
meeting exactly one of the first two indices.
Consequently $-\ell''(0)=r^2B/4=(n-\beta)\Delta/2$.
\end{proof}

Thus the coefficient of the lower comparison is attained in the
real family, and the upper coefficient in the complex sign family.
These examples do not assert separate optimal constants for every
simple Jordan algebra at fixed dimension.

\section{Conclusion}

The two experiments resolve different questions about the same
interaction. Distinct boundary energy sums and the two moment tests
fix the marginal of each sharp setting. A calibrated physical
exchange makes this marginal information a statement about the
whole joint state. It supplies exact local rotations. With continuity
on a triple the conditional probe argument eliminates every hidden
pair coordinate. Spanning preparations or separating readouts then
extend the reconstruction to all powers and their factors.

An independent return uses no access to a previous record. Its
energy cost controls the volume lost from product statistics, and
the marginal velocities give a strictly positive threshold for
every noncomplex candidate. This conclusion is local to the wire.
In particular, a fourth-order loss can be invisible to the quadratic
test and still drive a contrast to zero in the limit of many
repetitions at fixed duration.

\paragraph{Reproducibility.}
The source includes an exact-arithmetic Python script in comments
after the document. Copy the lines between the two checks markers,
remove the leading percent sign and following space from each line,
and run with Python~3 and SymPy. It checks the routing matrices,
the real exchange, conditional bounds for a common charge in
that example, both sign models in dimension two, the
fourth-order identity, probe polynomials at selected orders and
the real sharpness construction in orders two through five.
The general arguments are independent of these finite calculations.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\clearpage

\begingroup
\small\raggedright
\fontsize{10.2}{12.6}\selectfont

\endgroup
\end{document}